\documentclass[twoside,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[final]{microtype}
\usepackage{amsmath,mathtools}
\usepackage[preprint]{jmlr2e}
\long\def\acks#1{\vskip 0.3in\noindent{\large\bf Acknowledgments and Disclosure of Funding}\vskip 0.2in
\noindent #1}
\newcommand{\BlackBox}{\rule{1.5ex}{1.5ex}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{calc,positioning,arrows.meta}
\usepackage{subcaption}
\definecolor{ink}{HTML}{1F3A5F}
\definecolor{brick}{HTML}{9C3D2E}
\definecolor{wash}{HTML}{F3F6FA}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=brick,urlcolor=ink,
  pdftitle={More Data, More Clusters: Why HDBSCAN Fragments, and How to Fix It},pdfauthor={Tianhao Huang}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\P}{\mathbb{P}}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\Crit}{\operatorname{Crit}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}[1]{\mathbf 1\{#1\}}
\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\set}[1]{\{#1\}}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\pkg}[1]{\textsf{#1}}

\newcommand{\peak}{\operatorname{peak}}
\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}

\newcommand{\wht}[1]{\widehat{#1}}
\newcommand{\whp}{with high probability}
\newcommand{\hull}[1]{\widehat{#1}}
\newcommand{\step}[1]{\par\medskip\noindent\textit{#1}\enspace}

\setlist{itemsep=2pt,topsep=4pt}
\jmlrheading{}{2027}{}{}{}{}{Tianhao Huang}
\ShortHeadings{Why HDBSCAN Fragments, and How to Fix It}{Huang}
\firstpageno{1}

\begin{document}
\title{More Data, More Clusters:\\ Why HDBSCAN Fragments, and How to Fix It}
\author{\name Tianhao Huang \email tianhaohuang44@gmail.com \\
  \addr ORCID: \href{https://orcid.org/0009-0001-1221-3172}{0009-0001-1221-3172}}
\editor{}
\maketitle

\begin{abstract}%
With fixed parameters, HDBSCAN fragments as data accumulate. Two Gaussian blobs eight standard deviations apart are reported as $2$ clusters at $10{,}000$ points and as about $6{,}000$ at $150{,}000$. We prove that in two or more dimensions this happens to every distribution with a density: the number of clusters grows in proportion to the sample size $n$, at a rate that depends only on the dimension $d$ and the two parameters. The main cause is not the cluster tree, which becomes accurate as soon as \code{min\_samples} grows faster than $\log n$. It is the selection step, which scores a cluster by how long it survives: a small group that breaks off by accident resets the clock of the cluster it leaves. For smooth densities and two parameters of the same order $k\ll n$, HDBSCAN is consistent if and only if $k\gg n^{4/(d+4)}$. We then give a repair for which $k\gg\log n$ is enough: undo a split if its weaker side never becomes $\exp(\sqrt{2\log n/k})$ times as dense as the place of the split (for small $k$ we use a larger, more exact factor). The rule has no constant to tune, and it also yields a value of \code{min\_cluster\_size} for the unmodified algorithm. Among $377{,}899$ nearby stars, default HDBSCAN puts nearly all into one cluster, which swallows all eight well-known star clusters; with the rule each of them is a cluster of its own. On embeddings of eight complete image and text collections, the size read off the tree raised the average agreement with the known classes from $0.18$ to $0.49$. A Python package, \pkg{unshatter}, applies all this to fitted \pkg{hdbscan} models. It also corrects for the default spanning tree of the \pkg{hdbscan} package, a documented approximation that can draw the gaps between the largest clusters many times too wide.
\end{abstract}


\section{Introduction}\label{sec:introduction}

HDBSCAN \citep{campello2013,campello2015,mcinnes2017joss} is what many people reach for when they do not know how many clusters to expect. It is part of \pkg{scikit-learn} and of \pkg{RAPIDS cuML}, it is the clustering step of the topic model \pkg{BERTopic} \citep{grootendorst2022}, and astronomers use it to search the sky for star clusters. Its main parameter, \code{min\_cluster\_size}, reads like a statement of intent: report groups of at least this size. The default is $5$.

\begin{figure}[t]
\centering
\includegraphics{figures/fig-opening}
\caption{More data, more clusters. \emph{Left:} two Gaussian blobs, clustered by the \pkg{hdbscan} package with every parameter at its default. Colours distinguish clusters, grey points are labelled noise. \emph{Right:} the number of reported clusters for five distributions in the plane (medians over 2 to 20 samples). All of them approach the same line, as Theorem~\ref{thm:fragments} predicts. With the repair of Section~\ref{sec:fix} the two blobs remain two clusters.}
\label{fig:opening}
\end{figure}

Figure~\ref{fig:opening} shows what the default does to data that could hardly be easier: two round Gaussian blobs, eight standard deviations apart. With $10{,}000$ points HDBSCAN finds the two blobs. With $150{,}000$ points it reports $5{,}934$ clusters, and with $300{,}000$ points $11{,}964$. Other samples of these sizes give much the same. Nothing new has appeared in the data. More points of the same kind have made the answer worse.

\begin{table}[!b]
\centering\small
\begin{tabular}{@{}p{.285\textwidth}p{.475\textwidth}p{.17\textwidth}@{}}
\toprule
Your situation & What to do & Justification\\
\midrule
You keep the defaults & Expect about $0.04\,n$ clusters in two dimensions once $n$ is large, whatever the data & Theorem~\ref{thm:fragments}\\[2pt]
You know how small the groups of interest are & Set \code{min\_cluster\_size} to a third or half of the smallest, so that it grows \emph{in proportion to} $n$; leave \code{min\_samples} at 10 to 15 & Proposition~\ref{prop:fraction},\newline Section~\ref{sec:embeddings}\\[2pt]
You do not know & Run \code{unshatter.check(model)} and use the \code{min\_cluster\_size} that it reports & Corollary~\ref{cor:one}\\[2pt]
You want every group that the data support, large or small & Keep \code{min\_cluster\_size} small and undo accidental splits: \code{unshatter.repair(model)} & Theorem~\ref{thm:fix}\\
\bottomrule
\end{tabular}
\caption{The results as advice. Raising both parameters together also works, but it needs $k\gg n^{4/(d+4)}$ and blurs small groups (Theorem~\ref{thm:price}). In the \pkg{hdbscan} package, also set \code{approx\_min\_span\_tree=False} (Section~\ref{sec:tree}).}
\label{tab:advice}
\end{table}

Practitioners know the effect. The documentation of \pkg{BERTopic} advises to raise the minimum size from $10$ to ``100 or even 500'' when a corpus nears a million documents \citep{bertopicdocs}. In a census of star clusters HDBSCAN returned $7.1$ million clusters (duplicates included), ``almost all of which are astrometric false positives''; the authors call it ``overconfident, reporting dense random fluctuations of a given dataset as clusters'' \citep{hunt2023}. The opposite complaint is just as common. The FAQ of the \pkg{hdbscan} package has the entry ``I mostly just get one large cluster'' \citep{hdbscanfaq}. None of this is a quirk of particular data. In two or more dimensions fragmentation sets in for \emph{every} density once the sample is large enough, well separated groups included, and one giant cluster is often the stage before it.

\paragraph{Why it happens.} The main fault lies neither in the density estimate nor in the cluster tree. HDBSCAN first builds a tree of nested clusters, and in any fixed dimension this tree becomes accurate as soon as \code{min\_samples} grows faster than $\log n$ \citep{chaudhuri2014}. The trouble is how clusters are then chosen from the tree. A cluster is scored by how long it survives while the density threshold rises. Losing a few points at a time does not hurt it. But when a group of at least \code{min\_cluster\_size} points breaks off, the cluster is considered to have split. Its clock stops, and the remaining $99.9\%$ of its points start from zero under a new name. In a large sample such groups break off by accident all the time.

\paragraph{What to do about it.} A group that broke off by accident gives itself away: it never becomes much denser than the place where it broke off. Noise can lift it only by a limited factor, which depends on $n$ and on $k=\code{min\_samples}$. For large $k$ this factor is about $\exp(\sqrt{2\log n/k})$. For small $k$ it is larger: $26$ instead of $9$ at the default $k=5$ with $100{,}000$ points (Section~\ref{sec:fix}). So accidental splits can be recognized in the finished tree and undone. This takes a fraction of the time of the clustering. Table~\ref{tab:advice} lists the options. Our Python package \pkg{unshatter} (\url{https://github.com/rook1ess/unshatter}) carries them out on fitted models of \pkg{hdbscan} or \pkg{scikit-learn}. One more point concerns the \pkg{hdbscan} package. As its documentation says, its default tree is only an approximation. It is worst at the gaps between the largest clusters, and one argument switches it off (Section~\ref{sec:tree}).

\paragraph{What we prove.} We are not aware of any earlier result on whether the clusters that HDBSCAN selects converge to anything. Let $n$ independent points have a density on $\R^d$, $d\ge2$, and write $k$ for \code{min\_samples} and $m$ for \code{min\_cluster\_size}.
\begin{itemize}
\item \emph{With fixed parameters everything shatters} (Theorem~\ref{thm:fragments}). For every density, the number of clusters grows in proportion to $n$. The constant of proportionality and the distribution of the cluster sizes depend on $d$, $k$ and $m$, and on nothing else. In the plane, the default setting gives about $0.04$ clusters per point.
\item \emph{The exact price of avoiding accidents} (Theorem~\ref{thm:price}). For smooth densities and for $k$ and $m$ of the same order, as by default, and small compared with $n$, HDBSCAN is consistent \emph{if and only if} $k/n^{4/(d+4)}\to\infty$. In the plane $k$ must grow faster than $n^{2/3}$, where $\log n$ is enough to estimate the tree.
\item \emph{A repair that removes the price} (Theorem~\ref{thm:fix}). Undo a split unless each side later reaches $e^\tau$ times the density at the split, with $\tau=\sqrt{2\log n/k}$. Then $k\gg\log n$ suffices. Nothing in the threshold depends on the unknown density. The same test yields a value of \code{min\_cluster\_size} with which the \emph{unmodified} algorithm is consistent (Corollary~\ref{cor:one}).
\item \emph{The two parameters have different jobs} (Proposition~\ref{prop:fraction}). If $m$ is a fixed share of $n$, then $k$ may grow as slowly as we like.
\end{itemize}
Section~\ref{sec:algorithm} recalls the algorithm and defines what it should converge to. Sections~\ref{sec:fragments} to~\ref{sec:fraction} contain these results with the ideas behind them, and Section~\ref{sec:experiments} the experiments. All proofs are in the appendix.

\section{What HDBSCAN Computes}\label{sec:algorithm}

\subsection{The algorithm}

Let $X_1,\dots,X_n$ be points in $\R^d$. HDBSCAN has two parameters, $k=\code{min\_samples}$ and $m=\code{min\_cluster\_size}$. If only the second is given, the first is set to the same value.

Fix a radius $r$. Call a point \emph{core} if at least $k$ other points lie within distance $r$ of it, and join two core points if they are within distance $r$ of each other. We index the resulting graph by density rather than by radius. Let $v_d$ be the volume of the unit ball in $\R^d$, and write $G_h$ for the graph with radius
\begin{equation}\label{eq:radius}
  r_h=\Bigl(\frac{k}{n\,v_d\,h}\Bigr)^{1/d},
  \qquad\text{equivalently}\qquad
  h=\frac{k}{n\,v_d\,r_h^{\,d}} .
\end{equation}
So a point is core at level $h$ when its $k$-nearest-neighbour density estimate is at least $h$.

As $h$ grows, the connected components of $G_h$ lose points and break apart. HDBSCAN follows the components that have at least $m$ points and gives each an identity. When such a component breaks,
\begin{itemize}
\item if exactly one piece has at least $m$ points, that piece \emph{keeps the identity} and the other points fall out as noise;
\item if two or more pieces have at least $m$ points, the old cluster ends and each of these pieces starts as a \emph{new} cluster. We call this a \emph{split};
\item if no piece has $m$ points, the cluster ends.
\end{itemize}
The clusters form a tree, the \emph{condensed tree}, whose root is the whole sample.\footnote{A point that becomes core can join several pieces at the same radius. We then let the cluster split into all of them at once. Software breaks such ties by a sequence of two-way splits. Theorem~\ref{thm:price} (for $m\ge3$) and Theorem~\ref{thm:fix} hold under either convention. The constants of Theorem~\ref{thm:fragments} depend on it a little (Table~\ref{tab:constants}).}

One step remains: choosing clusters from the tree. Measure levels by $\lambda=h^{1/d}$, which is proportional to $1/r_h$, and let $C(\lambda)$ be the points in cluster $C$ at level $\lambda$. The \emph{stability} of $C$ is
\begin{equation}\label{eq:stability}
  S(C)=\int \abs{C(\lambda)}\,d\lambda ,
\end{equation}
the number of its points weighted by how long they stay. HDBSCAN selects, among all sets of clusters in which none contains another and the root is left out, one with the largest total stability. This is called \emph{excess of mass} selection. Every selected cluster is reported with all the points it had at birth. Points in no selected cluster are labelled noise.

\subsection{The target}\label{sec:target}

What should the output converge to? Run the same procedure on the density itself. Replace the components of $G_h$ by the connected components of $\set{x:f(x)>h}$, counts by probabilities, and ignore $m$. A component of $\set{f>h}$ splits when $h$ passes the value of $f$ at certain saddle points, and dies at a mode. Stability becomes $\int P(C(\lambda))\,d\lambda$, and the same selection rule picks a family of regions $T_1,\dots,T_q$, the \emph{target}. This is what HDBSCAN would report if it knew the density. It need not contain one region per mode: two peaks with a shallow valley between them may score higher as one cluster. If $f$ has a single mode then the root never splits, and the target is empty.

We compare the output with the target in the strict sense. Let $D_n=1$ if the number of reported clusters is not $q$. Otherwise let $D_n$ be the fraction of the $n$ points that are labelled wrongly, noise included, under the best matching of the reported clusters to $T_1,\dots,T_q$. We say that HDBSCAN is \emph{consistent} if $D_n\to0$ in probability.

The theorems about consistency are proved for the following class of densities.

\begin{definition}[Regular density]\label{def:regular}
Let $d\ge2$. A probability density $f$ on $\R^d$ is \emph{regular} if it is positive and three times continuously differentiable, and
\begin{enumerate}[label=(\alph*)]
\item its critical points are non-degenerate, and at each level at most one component of $\set{f>h}$ breaks, and it breaks into exactly two;
\item far from the origin it decreases at a steady rate: there are constants $0<a\le A$ and $t_0\ge1$ and a function $w\colon[t_0,\infty)\to[1,\infty)$, with $w(s)\le A\,w(t)$ whenever $\frac12\le s/t\le2$, such that for all $\abs x=t\ge t_0$
\begin{equation}\label{eq:tails}
  d+a\,w(t)\;\le\;-x\cdot\nabla\log f(x)\;\le\;\abs x\,\abs{\nabla\log f(x)}\;\le\;A\,w(t);
\end{equation}
\item a single family of regions attains the maximal total stability.
\end{enumerate}
\end{definition}

Condition (b) holds for every finite mixture of non-degenerate Gaussians, with $w(t)=t^2$, and for every finite mixture of multivariate Student $t$ distributions, with $w=1$. Conditions (a) and (c) exclude coincidences: two breaks at exactly the same height, or two selections with exactly the same score. Peaks may have the same height, as in Figure~\ref{fig:opening}.

Throughout, $k$ and $m$ may depend on $n$, and $a_n\ll b_n$ means $a_n/b_n\to0$. In \pkg{hdbscan}, \code{min\_samples} counts the other points, as our $k$ does. In \pkg{scikit-learn} it includes the point itself, so our $k$ is one less.

\section{With Fixed Parameters, Every Data Set Shatters}\label{sec:fragments}

Keep $k$ and $m$ fixed and let the sample grow. The following theorem needs no assumption on the density at all.

\begin{theorem}[Fixed parameters]\label{thm:fragments}
Let $d\ge2$, $k\ge1$ and $m\ge2$ be fixed, and let $X_1,X_2,\dots$ be independent points from any probability density on $\R^d$. There is a probability distribution $\pi$ on $\set{0,m,m+1,\dots}$ with $0<\pi(0)<1$ that depends only on $d$, $k$ and $m$, such that in probability as $n\to\infty$:
\begin{enumerate}[label=(\roman*)]
\item the fraction of points that are labelled noise tends to $\pi(0)$, and for every $j\ge m$ the fraction of points in reported clusters of exactly $j$ points tends to $\pi(j)$;
\item the number of reported clusters, divided by $n$, tends to $c_{d,k,m}=\sum_{j\ge m}\pi(j)/j>0$;
\item the largest reported cluster contains a vanishing fraction of the points.
\end{enumerate}
\end{theorem}

So in a large sample the number of clusters, their sizes, and the amount of noise are decided by the dimension and the two parameters. Only the locations of the clusters still depend on the data. Figure~\ref{fig:opening} (right) shows how five very different distributions in the plane approach the same line. Table~\ref{tab:constants} lists estimates of the constants.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}l@{\hspace{16pt}}rr@{\hspace{16pt}}rr@{\hspace{16pt}}rr@{}}
\toprule
 & \multicolumn{2}{c}{$k=m=5$} & \multicolumn{2}{c}{$k=m=10$} & \multicolumn{2}{c}{$k=m=15$}\\
dimension & clusters & noise & clusters & noise & clusters & noise\\
\midrule
$d=2$ & 37.9 & 46\% & 13.6 & 57\% & 7.5 & 63\%\\
$d=3$ & 26.8 & 65\% & 7.9 & 78\% & 3.9 & 83\%\\
$d=5$ & 16.3 & 81\% & 3.5 & 91\% & -- & --\\
\bottomrule
\end{tabular}
\caption{What HDBSCAN reports in the limit, for \emph{every} distribution with a density: number of clusters per $1{,}000$ points, and share of points labelled noise (estimates of $1000\,c_{d,k,m}$ and $\pi(0)$). The \pkg{hdbscan} package breaks ties by two-way splits, which makes the numbers of clusters a little larger: $39.7$ and $44\%$ in the first cell. The values are means over the samples without a giant cluster. At the sizes that we could run, some samples still have one, and this is so in every cell: in a separate run with $20$ samples of $200{,}000$ points per cell there were $1$, $1$ and $2$ such samples for $d=2$, and $3$, $6$ and $12$ for $d=3$ (with $k=5$, $10$ and $15$). For $d=5$, $k=15$ no sample of $60{,}000$ points had shattered.}
\label{tab:constants}
\end{table}

The reason is that nothing in the problem grows with $n$. Zoom in on a point so that the distance to its neighbours stays of order one. Around it the sample then looks like a uniform random scatter, whatever the density was. In such a scatter there are always places where two small groups of at least $m$ points are connected to each other more loosely than within. The appendix shows the following for all but a small fraction of the sample points, at all thresholds simultaneously: if the component of a point extends over a large distance, it contains such a pair close to the point. A large cluster therefore splits almost as soon as it is born. It earns almost no stability and loses to its own fragments. Once large clusters are out of the game, the label of a point is determined by its immediate surroundings, and averages over the sample converge. The proof is elementary. It uses no theorem about percolation, neither the uniqueness of an infinite cluster nor the decay of finite ones.

The theorem says nothing about the sample size at which shattering sets in, and this varies. At the default parameters a single Gaussian in the plane is usually in pieces at $n=3{,}000$. Two well separated ones hold out longer, and then each falls apart at a sample size of its own. We drew $40$ samples of each size from the distribution in Figure~\ref{fig:opening}. With $10{,}000$ points neither blob was in pieces in any of them. With $50{,}000$ points neither was in $14$ samples, one of them in $16$ (about $1{,}000$ clusters), and both in $10$ (about $2{,}000$). With $150{,}000$ points both were in pieces in $39$ samples, and with $300{,}000$ in all.%
\unskip\ A ring with a blob in its middle shatters later still. Before a sample shatters, one cluster often swallows nearly everything. Section~\ref{sec:map} maps out this intermediate stage. It lasts longer if the parameters are larger, and also in higher dimensions. For uniform points it fades very slowly. At the default parameters, $6$ of $100$ samples of $200{,}000$ uniform points on a square still had a giant cluster, and $24$ of $100$ samples in a cube; with $3{,}000$ points it was $6$ and $43$.%
\unskip\ A giant cluster survives if no small group joins it over a long enough range of $\lambda$, and by a heuristic argument the longest range of this kind shrinks only like a power of $\log n$.

\section{What It Takes to Avoid Accidents}\label{sec:price}

\subsection{The clock that gets reset}

If fixed parameters fail, $k$ and $m$ must grow with $n$. How fast? One might expect that logarithmic growth is enough. For $k\gg\log n$ every density estimate in the sample is accurate to within a vanishing relative error, uniformly, and the tree of components of $G_h$ converges to the tree of the density \citep{chaudhuri2014}. But excess of mass selection uses more than the shape of the tree. It uses the \emph{lifetimes} of the clusters in it, and these are fragile.

\begin{figure}[t]
\centering
\includegraphics{figures/fig-clock}
\caption{The cluster tree of $6{,}000$ points from two Gaussian blobs ($k=m=8$), drawn as a river whose width is the number of points that are still connected. Every change of colour is a new cluster. \emph{Left:} each time a few points break off, HDBSCAN renames what is left. The two blobs change their names $30$ and $34$ times before $95\%$ of their points are gone. \emph{Right:} the same tree after accidental splits are undone.}
\label{fig:clock}
\end{figure}

Figure~\ref{fig:clock} shows the mechanism on real output. Follow one of the two blobs as the density threshold rises. At some moment a group of a few points breaks off at its edge. If the group has fewer than $m$ points, HDBSCAN treats it as noise and the blob lives on. If it has $m$ points or more, the blob has \emph{split}: its clock stops, and its remaining points, which may be $99.9\%$ of it, start again under a new name with a clock at zero. The heights of all density estimates may be right to three digits. The lifetimes are still wrong, because each accident cuts a long life into two shorter ones. When the longest of the pieces has become short enough, the fragments win.

So the question is how large $k$ must be to rule out accidents altogether.

\subsection{The exact rate}

\begin{theorem}[The price of default selection]\label{thm:price}
Let $f$ be a regular density on $\R^d$, $d\ge2$, and let $1\le k=o(n)$.
\begin{enumerate}[label=(\alph*)]
\item If $k/n^{4/(d+4)}\to\infty$, then HDBSCAN is consistent for every choice of $2\le m=o(n)$.
\item If $k/n^{4/(d+4)}$ stays bounded and $2\le m\le Bk$ for a constant $B$, then HDBSCAN is not consistent: there is $\eta>0$ such that $\liminf_n\P(D_n>\eta)>0$. If $k/n^{4/(d+4)}\to0$, then even $\P(D_n>\eta)\to1$.
\end{enumerate}
\end{theorem}

In particular, for the default choice $m=k$, \emph{HDBSCAN is consistent if and only if $k\gg n^{4/(d+4)}$}. No constant factor is enough: along $k=Cn^{4/(d+4)}$ it fails with a probability that stays away from zero, however large $C$ is.

\begin{center}\small
\begin{tabular}{@{}lccccc@{}}
\toprule
dimension $d$ & 2 & 3 & 4 & 5 & 10\\
\midrule
required growth of $k$ & $n^{2/3}$ & $n^{4/7}$ & $n^{1/2}$ & $n^{4/9}$ & $n^{2/7}$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Where the exponent comes from.} Accidents are most likely where the density is flat, and a smooth density is flattest at its critical points: its peaks and the saddles between them. A ball with $k$ points has radius of order $r=(k/n)^{1/d}$. On a slope, moving by one radius changes the density by about $r$. At a critical point it changes only by about $r^2$. The count in the ball fluctuates by a relative amount of $k^{-1/2}$. So noise cannot create an island at a critical point if $k^{-1/2}\ll r^2=(k/n)^{2/d}$, and this is the condition $k\gg n^{4/(d+4)}$.

These are also the two sides of a familiar trade-off. For a nearest-neighbour density estimate, $k^{-1/2}$ is the standard deviation and $(k/n)^{2/d}$ the bias, and $k\asymp n^{4/(d+4)}$ balances them, which minimizes the error \citep{mack1979}. The theorem can thus be read as follows: \emph{default HDBSCAN works exactly when its density estimate is oversmoothed.}

\paragraph{Why one island is fatal.} The condition is necessary because of where the islands appear. Let $p$ be the saddle at which the density first splits into two regions. Since $d\ge2$, the density decreases from $p$ in some direction. Somewhat downhill, it is still flat enough for noise to raise an island of $m$ points (Figure~\ref{fig:saddle}). At the level of this island the two regions are still connected through $p$. Now the selection rule is in a bind. Every cluster in the tree is either reported, or contains a reported one, or is contained in one. If the island or a part of it is reported, there is a tiny cluster that should not exist. If it is contained in a reported cluster, then this cluster was born before the two regions separated, and it contains both. In either case the result is wrong.

\begin{figure}[t]
\centering
\includegraphics{figures/fig-saddle}
\caption{Where an accident is fatal (a drawing, not data). Downhill from the saddle $p$ noise raises an island that is surrounded by a gap. At the level $h$ of the island the two regions are still connected through $p$. Therefore the island cannot be told apart from a cluster, and no cluster that contains it can be right.}
\label{fig:saddle}
\end{figure}

The theorem counts a single superfluous cluster as a failure, however small. Well below the critical rate the failure is not small. Section~\ref{sec:map} shows that one cluster then absorbs several clearly separated groups, and that at still smaller $k$ everything shatters.

\section{Undoing Accidental Splits}\label{sec:fix}

Raising $k$ to $n^{4/(d+4)}$ is a high price. It blurs the density, and no group with fewer than $k$ points can be seen any more. But there is no need to prevent accidents. It is enough to recognize them.

\subsection{The rule}

A real cluster has a density peak of its own. When it separates from its neighbour, it goes on to reach much higher densities. A group that broke off by accident has no peak. It looks denser than its surroundings because of noise, and noise can lift it only so far.

\begin{quote}
\textbf{Rule.} Let $\tau>0$. For a new cluster $b$ that is born in a split at level $h$, let $\peak(b)$ be the highest level at which $b$ still contains a component with at least $k$ points, whether or not $b$ itself still has $m$ points there. If there is none, $\peak(b)=0$. \emph{If $\peak(b)<e^\tau h$, remove $b$:} its points become noise at level $h$. If only one child of the split is left, it keeps the identity of the parent, as if nothing had happened. If none would be left, keep the one with the highest peak (any of them if all peaks are $0$). Then select clusters by excess of mass as usual.
\end{quote}

The rule needs only the tree that HDBSCAN has already built. In terms of the distances that HDBSCAN reports, $h$ is proportional to $\lambda^d$, so the test compares $\lambda_{\mathrm{peak}}/\lambda_{\mathrm{split}}$ with $e^{\tau/d}$. One pass over the tree from the leaves to the root is enough. Peaks are measured on components with $k$ points, whatever $m$ is; if $m\ne k$, condense the tree once more with $k$ to find them. So each split gets one verdict, which does not depend on \code{min\_cluster\_size}.

\begin{theorem}[The repaired version]\label{thm:fix}
Let $f$ be a regular density on $\R^d$, $d\ge2$. Let $\log n\ll k\ll n$, $2\le m=o(n)$, and let $\tau=\tau_n\to0$ with
\begin{equation}\label{eq:threshold}
  \tau_n\ge\sqrt{\frac{2\log n}k}.
\end{equation}
Then HDBSCAN with the rule above is consistent.
\end{theorem}

The condition on $k$ has dropped from $n^{4/(d+4)}$ to $\log n$. For a million points in the plane, $n^{2/3}$ is $10{,}000$ and $\log n$ is $14$. The threshold is explicit. It contains no constant that depends on the density, and nothing has to be estimated.

The proof shows more: \whp\ the splits of the cleaned tree correspond one to one to the splits of the density. So the cleaned tree has exactly one leaf for each density peak. This makes another option of the package usable, \code{cluster\_selection\_method="leaf"}, which reports the leaves instead of maximizing the stability. On the original tree most leaves are accidents.

\paragraph{Why this threshold.} By the Chernoff bound, a given sample point has probability about $e^{-k\tau^2/2}$ to see $k$ neighbours where only $e^{-\tau}k$ were expected. At the threshold \eqref{eq:threshold} this is $1/n$. So $e^\tau$ is the factor by which the luckiest of the $n$ points overstates its density. This alone would not prove the theorem: an island also needs a gap around it, and noise could raise the island by one half and lower the gap by the other half, which is much cheaper. What saves the constant is that neither the island nor the gap is a single point. The test looks at groups of at least $k$ points, so a whole ball has to look too dense, and a whole ring around it has to look too sparse, both in the same place. The proof shows that the probability of this is at most $n^{-1.26}$ in the plane, and smaller in higher dimensions, at each of fewer than $n$ possible places. Along a slope a cheaper way to cut off an island exists, but steep places are too few for it to matter.

\paragraph{Small $k$.} For $k$ below about $30$ the normal approximation behind \eqref{eq:threshold} understates large upward fluctuations. We recommend, and use in all experiments, the exact exponent of the Poisson tail: let $\tau$ solve
\begin{equation}\label{eq:poisson}
  k\,(\tau-1+e^{-\tau})=\log n .
\end{equation}
This $\tau$ is always at least $\sqrt{2\log n/k}$ and asymptotically equal to it, so Theorem~\ref{thm:fix} applies. Equation~\eqref{eq:poisson} also gives every cluster a score that is easy to read. If a cluster rises to $e^t$ times the density at which it split off, then
\begin{equation}\label{eq:evalue}
  E=n\exp\bigl(-k\,(t-1+e^{-t})\bigr)
\end{equation}
is the number of sample points at which noise alone would be expected to produce such a rise. The rule keeps clusters with $E\le1$.

\paragraph{Thin clusters.} The theorem is about $d\ge2$, where a gap has to surround an island. On a line a single sparse spot is a complete gap. The peak and the gap can then sit in different places, and noise can produce each of them separately. It lifts a spot by a factor of at most $e^\tau$, and it lowers a spot by at most $e^\sigma$, where $k\,(e^\sigma-1-\sigma)=\log n$ by the bound for the lower tail. So on a line $\tau$ alone is not enough, and $\tau+\sigma$ is safe. Real data often lie along bands and tubes, which are thick for the nearest neighbours of a point and look like a line from farther away. The software measures the local dimension at the two scales that matter and adds the appropriate share of $\sigma$ (Appendix~\ref{app:details}). For data that fill the plane or a higher dimensional space nothing changes.

\paragraph{The limit of resolution.} The rule cannot separate a real valley from noise if the valley is too shallow. Two groups whose common valley is $\varrho$ times as dense as the lower of their peaks are kept apart, up to the noise in the height of the peaks, if $e^\tau\le1/\varrho$, that is, if
\begin{equation}\label{eq:resolution}
  k\ge\frac{\log n}{\log(1/\varrho)-1+\varrho}.
\end{equation}
For $\varrho=\frac12$ and $n=100{,}000$ this is $k=60$; for $\varrho=\frac14$ it is $k=19$. This answers the question of how to choose \code{min\_samples}: decide how shallow a valley should count, and use \eqref{eq:resolution}. At the default $k=5$ a cluster must rise to $26$ times the density of its surroundings before it can be told from noise at this sample size.

\subsection{One number for the unmodified package}

Sometimes the clustering step cannot be changed. Then the same test yields a value for \code{min\_cluster\_size}.

\begin{corollary}\label{cor:one}
Under the conditions of Theorem~\ref{thm:fix}, let $\wht m$ be the smallest integer $m'\ge m$ such that every child of every split passes the test when the tree is condensed with minimum cluster size $m'$. Then $\wht m/n\to0$ in probability, and unmodified HDBSCAN with $\code{min\_samples}=k$ and $\code{min\_cluster\_size}=\wht m$ is consistent.
\end{corollary}

For two-way splits, $\wht m$ is one more than the largest size that the smaller side of a failing split has, and the same pass over the tree finds it. The price for using a single number is that a large accidental group in one place hides real small groups everywhere else. The rule itself acts locally and does not have this problem.

\subsection{Why a ratio}

The \pkg{hdbscan} package has an option, \code{cluster\_selection\_persistence}, that also removes short-lived clusters before the selection. It is off by default. It compares the \emph{difference} $\lambda_{\mathrm{peak}}-\lambda_{\mathrm{split}}$ of inverse distances with a fixed number. But noise acts on counts, so its effect on a density is proportional to this density. In a dense region differences of $\lambda$ caused by noise are large, and in a sparse region real differences are small, so no single number suits both; and the right number changes when the data are rescaled. The ratio has neither problem, and a theorem supplies its value.

\section{Setting \texorpdfstring{\code{min\_cluster\_size}}{min\_cluster\_size} as a Share of the Data}\label{sec:fraction}

There is a second way out, which needs no new rule but some knowledge of what one is looking for. Accidental pieces are numerous but small: together they contain a vanishing part of the sample. If \code{min\_cluster\_size} is a fixed \emph{share} of the data, they never count as splits.

The target then changes, because groups below this share cannot be seen. For $\eps\in(0,1)$ let $T^\eps$ be the family of regions that the selection rule picks from the density when only components with probability at least $\eps$ are followed.

\begin{proposition}[A share of the data]\label{prop:fraction}
Let $f$ be a regular density on $\R^d$, $d\ge2$, let $m/n\to\eps\in(0,1)$, and let $k\to\infty$ with $k=o(n)$, as slowly as we like. Suppose that no component of $\set{f>h}$ has probability exactly $\eps$ when it splits off, and that the selection on the density is unique. Then HDBSCAN is consistent for the target $T^\eps$.
\end{proposition}

So the two parameters play different roles. In this regime \code{min\_cluster\_size} grows \emph{in proportion to} $n$, while \code{min\_samples} may stay almost constant. Tying them together, as the default does, leaves only the narrow way of Theorem~\ref{thm:price}: if $k=m$ is a fixed share of the data, the density estimate is blurred beyond repair; if it is a fixed number, the sample shatters; and in between it takes $k\gg n^{4/(d+4)}$.

Which share? It must be smaller than the smallest group of interest, with a margin, because a group that separates from a close neighbour has already lost its outskirts. And it should not be much smaller, because real data have structure inside the groups. One safe bound is simple: if $m$ is larger than half a group, the group cannot be split into two reported clusters, since both would need $m$ points. In our experiments a third to a half of the size of the smallest group of interest works well when groups are clearly separated (Section~\ref{sec:embeddings}).

\section{Experiments}\label{sec:experiments}

All experiments use the \pkg{hdbscan} package, version 0.8.44. Both parameters are set to the same value $k$, as by default, unless we say otherwise. The spanning tree is the exact one; the package's default is an approximation, and Section~\ref{sec:tree} shows what it does. ``Repaired'' means the rule of Section~\ref{sec:fix} with the threshold \eqref{eq:poisson} and, for the embeddings, with the allowance for thin clusters. Appendix~\ref{app:details} contains the details.

\subsection{Right, one giant cluster, shattered}\label{sec:map}

Three Gaussians in the plane, with neighbouring centres four standard deviations apart, are easy to tell apart by eye. (Their three saddles have the same height. Definition~\ref{def:regular} excludes this, but in a sample the tie is broken by chance, and the target is clear.) Figure~\ref{fig:map} shows what HDBSCAN makes of them for sample sizes from $2{,}500$ to $640{,}000$ and for $k$ from $5$ to $640$.

\begin{figure}[t]
\centering
\includegraphics{figures/fig-map}
\caption{Three Gaussian blobs in the plane. Each cell of the two maps summarizes ten samples. \emph{Right}: exactly three clusters that agree with the blobs. \emph{Right, plus a few small clusters}: the three blobs and at most $27$ others. \emph{One giant cluster}: a cluster holds more than $60\%$ of all points. \emph{Shattered}: more than $30$ clusters. \emph{Blobs not separated}: everything else. The panel on the right shows the value of $k$ at which half of the samples come out right.}
\label{fig:map}
\end{figure}

The stock algorithm has a diagonal border. Above it the result is right. Just below it a few small clusters, typically two to seven, turn up beside the three blobs. Farther down HDBSCAN returns \emph{one giant cluster}, typically with $94\%$ of all points, although the three blobs are plainly separate. At the bottom the sample is shattered. So at a fixed $k$ a growing sample passes through all these stages. With $k=28$ every sample is right at $n=5{,}000$, and half of them at $20{,}000$. At $160{,}000$ and beyond, every sample gives one giant cluster, which will eventually fall to pieces. The giant cluster is the accident of Figure~\ref{fig:saddle} in its severe form: a group broke off so early that the next cluster in the tree still contained nearly everything and got the longest life. Whoever sees such a result may conclude, with the FAQ, that the data are one large glob.

With accidental splits undone the border is flat. From $k=20$ on, $924$ of $930$%
\unskip\ of the samples come out right, and the exceptions have at most $5{,}000$ points. (As everywhere in this section, this is with the exact spanning tree. Section~\ref{sec:tree} gives the error rates with the default tree.) For smaller $k$ the rule declares the blobs inseparable, and for $k=5$ and $7$ nearly always. This is the limit of resolution. The valleys here are $0.27$ times as dense as the peaks, for which \eqref{eq:resolution} gives $k=14$ for $n=2{,}500$ and $k=24$ for $n=640{,}000$. At this value of $k$, half of the samples with $2{,}500$ points come out right, four of five with $10{,}000$, and practically all with $40{,}000$ or more. In large samples the formula is on the safe side, because noise also lifts the peaks of the real clusters: from $160{,}000$ points on, $k=12$ is enough for most samples.

The right panel of Figure~\ref{fig:map} follows the border to $2.6$ million points. The value of $k$ that the stock algorithm needs grows from $13$ for $n=2{,}500$ to $412$ for $n=2{,}560{,}000$, and it grows faster and faster: like $n^{0.45}$ up to $40{,}000$ points, and like $n^{0.56}$ from $160{,}000$ points on (standard errors of $0.01$). The repaired version needs between $11$ and $16$, whatever the sample size.%
\unskip\ Theorem~\ref{thm:price} predicts that the exponent ends at $2/3$. It gets there slowly, and there is a reason. At a critical point noise loses against the density when $k^{-1/2}\ll r^2$, but on a slope already when $k^{-1/2}\ll r$, that is, for $k\gg n^{2/(d+2)}$, here $n^{1/2}$. Slopes cover most of the plane, so in samples of moderate size the accidents that matter happen there. The neighbourhoods of the critical points decide in the limit.

\subsection{The default spanning tree is an approximation}\label{sec:tree}

HDBSCAN reads its clusters off a minimum spanning tree. For data with up to $60$ columns and the usual metrics the \pkg{hdbscan} package grows this tree in sweeps. In each sweep every component looks for the nearest point outside, and bounds on these distances tell the search which parts of the data it can skip. Once components have been joined, the old bounds can be too small. By default, with \code{approx\_min\_span\_tree=True}, the package keeps them to save time, and resets them only after a sweep that has joined nothing. The package is open about this. Its documentation calls the tree approximate, says that the clustering ``may be of marginally lower quality'', and adds: ``If you are willing to sacrifice speed for correctness you may want to explore this; in general this should be left at the default True.''

The last piece of advice would be right if the errors were spread evenly. Our measurements show that they are not. The old bounds are smallest in the dense places. In the last sweeps, when whole clusters are joined, they can exclude these places from the search. Then only the sparse outskirts are searched, and the edge found there can be many times too long. So the errors are rare, but they sit where they do most harm: at the edges between the largest clusters. In $60$ samples of the three blobs of Figure~\ref{fig:map} with $10{,}000$ points, $38$ of the $120$ edges between blobs were too long in the default tree, against $0.02\%$ of all other edges.%

\begin{table}[t]
\centering\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrr@{\hspace{14pt}}rr@{\hspace{14pt}}rrr@{\hspace{14pt}}rr@{}}
\toprule
& & & \multicolumn{2}{c@{\hspace{14pt}}}{HDBSCAN wrong} & \multicolumn{3}{c@{\hspace{14pt}}}{repaired version wrong} & \multicolumn{2}{c@{}}{gap drawn too wide}\\
$n$ & $k$ & samples & default tree & exact & default & corrected & exact & by $>10\%$ & at most\\
\midrule
$10{,}000$ & 20 & 100 & 83 & 80 & 8 & 3 & 3 & 44\% & 2.8\\
 & 40 & 100 & 18 & 0 & 17 & 0 & 0 & 62\% & 5.4\\
 & 80 & 100 & 28 & 0 & 28 & 0 & 0 & 59\% & 4.3\\
\addlinespace[2pt]
$40{,}000$ & 20 & 100 & 100 & 100 & 2 & 0 & 0 & 30\% & 3.8\\
 & 40 & 100 & 76 & 72 & 11 & 0 & 0 & 40\% & 5.4\\
 & 80 & 100 & 29 & 0 & 29 & 0 & 0 & 57\% & 5.7\\
 & 160 & 100 & 37 & 0 & 37 & 0 & 0 & 65\% & 4.2\\
\addlinespace[2pt]
$160{,}000$ & 20 & 30 & 30 & 30 & 0 & 0 & 0 & 27\% & 1.2\\
 & 80 & 30 & 25 & 21 & 8 & 0 & 0 & 50\% & 6.2\\
 & 320 & 30 & 9 & 0 & 9 & 0 & 0 & 70\% & 3.3\\
\bottomrule
\end{tabular}
\caption{The three blobs of Figure~\ref{fig:map}, clustered with the default spanning tree of the package and with the exact one. \emph{Wrong}: not exactly three clusters, one for each blob. \emph{Corrected}: the software has looked for missed connections around the supported clusters and put them in. The last two columns say how often the default tree draws a gap between two blobs more than $10\%$ too wide, and the largest factor.}
\label{tab:tree}
\end{table}

Table~\ref{tab:tree} shows the consequences for the three blobs. Suppose that the gap between one blob and the other two is drawn several times too wide. Then the other two seem to stay together over a long range of densities, and the selection reports them as one cluster. Of the $487$ samples that HDBSCAN gets right with the exact tree, it gets $136$ wrong with the default tree, which is $28\%$. The opposite happened $4$ times.%

The three blobs are a sensitive test, because they are only four standard deviations apart. In other layouts with this distance the default tree also changes the result often, but not always for the worse (Table~\ref{tab:layouts}). For five or ten blobs at random places, at least four standard deviations apart, HDBSCAN found all of them only with the exact tree in $32$ of $400$ samples, and only with the default tree in $40$. With at least five standard deviations between all blobs and $10{,}000$ points, the number of clusters differed in $1$ of $1{,}200$ samples. Where the number is the same, so are the clusters, in all but $3$ of $2{,}145$ samples, and only the amount of noise can differ: a gap that is drawn too wide lets a cluster start at a lower density.%
\unskip\ So the reason to prefer the exact tree is not that it always finds more. It is that its result is the one that HDBSCAN defines, and the one that our theorems are about. The errors become more frequent when $k$ grows, and a user who raises \code{min\_samples} to avoid accidents, as Theorem~\ref{thm:price} demands, should ask for the exact tree as well. On the embeddings of Section~\ref{sec:embeddings} the default tree draws some gap between supported clusters more than $10\%$ too wide in $66$ of $72$ runs, in the worst case by a factor of $46$. The number of clusters that HDBSCAN reports then differs in $42$ runs. The agreement with the classes changes by less than $0.1$ in every run and not at all on average.%

It has been known since 2017 that this option can change the clustering, and one of the authors of the package then pointed to the same remedy \citep{hdbscan105}. \citet{caren2026} traced a large change to the bounds that are not reset: on a set of $2{,}594$ documents the default tree gave $13$ topics and the exact one $2$. We are not aware of a systematic test.

The remedy is a single argument, \code{approx\_min\_span\_tree=False}. It costs little in few dimensions: in the plane at most $15\%$ more time in our runs, and $22\%$ (the median) for the embeddings, which have five dimensions. In $10$ dimensions a fit took up to $2.2$ times as long, and in $20$ up to $3.5$ times.%
\unskip\ With more than $60$ columns the argument is not needed, because the package then uses Prim's algorithm by default, which is exact. \pkg{scikit-learn} always builds the exact tree. For metrics that need a ball tree, the search can miss a connection even with this argument, though rarely: \citet{hdbscan729} found this in $2$ of $468$ trees at the default leaf size. Our package uses the exact tree by default. If it is given a model that was fitted with the default tree, it searches around every supported cluster for connections that are shorter than the one in the tree, and puts them in. With hundreds of clusters it is faster to build the exact tree, and then it does that. Without this step the rule would inherit the errors of the tree in $147$ of the $790$ samples of Table~\ref{tab:tree}. With it, the number of clusters is the same as with the exact tree in all of them.%

\subsection{Is the threshold right?}\label{sec:calibration}

In data with a single density peak every split is an accident. We drew $5{,}070$ such data sets: Gaussian, uniform on a cube, and Student $t$ with three degrees of freedom, in dimensions 2, 3, 5 and 10, with $1{,}000$ to $100{,}000$ points and $k$ from 5 to 60. HDBSCAN reported clusters in $2{,}813$ of them. For every split we measured how far its weaker side rises. Figure~\ref{fig:noise} compares the largest rise in each data set with the threshold. \emph{It never reached the threshold.} The closest case, in the plane with $k=5$, came within $1.5\%$. With increasing $k$ or $d$ the threshold becomes more and more cautious. So the rule reported no cluster in any of the $5{,}070$ data sets. Another $240$ data sets with a single peak went into Figure~\ref{fig:opening}, all with $k=5$; there the threshold was exceeded once.

Clusters along a line, a narrow band or a tube need the allowance for thin clusters. In $3{,}300$ data sets with one such cluster the threshold \eqref{eq:poisson} alone was exceeded $924$ times, and with the allowance $16$ times, by at most $10\%$. Clusters that mix thick and thin parts are harder and need $k\ge10$ or more (Appendix~\ref{app:details}).

\begin{figure}[t]
\centering
\includegraphics{figures/fig-noise}
\caption{Data with a single peak. Each dot is one data set: the largest rise $\log(\peak(b)/h)$ of the weaker side of a split, divided by the threshold $\tau$ of \eqref{eq:poisson}. Zero means that there was no split. The rule is mistaken when a dot crosses the line. None of $5{,}070$ does.}
\label{fig:noise}
\end{figure}

\subsection{Nearby stars}\label{sec:stars}

Star clusters are groups of stars that were born together and still move together. HDBSCAN is a popular tool for finding them, and for the closest ones the answer is known. We took all sufficiently bright and well measured stars within $200$ parsec from the catalogue of the \emph{Gaia} satellite \citep{gaiadr3}: $377{,}899$ points in five dimensions, three for the position and two for the motion across the sky. Eight well-known star clusters lie in this volume, among them the Pleiades and the Hyades, which anyone can see without a telescope.

\begin{figure}[t]
\centering
\includegraphics{figures/fig-stars}
\caption{The whole sky: $377{,}899$ stars within $200$ parsec, clustered by position and motion. \emph{Left:} the default finds one cluster that contains nearly all stars (yellow) and a speck of $12$ stars (red). \emph{Right:} the same tree after accidental splits are undone. Each of the eight known star clusters is now a cluster of its own (names with lines). The Scorpius--Centaurus association, the nearest large group of young stars, appears in several parts. Grey points are labelled noise. Only every sixth grey or yellow point is drawn.}
\label{fig:stars}
\end{figure}

Figure~\ref{fig:stars} shows the result. With default parameters HDBSCAN reports two clusters. One of them contains all but $107$ stars, and all eight star clusters with it. The other is a speck of $12$ stars. The specks depend on how the package breaks ties between equal distances: in five random orders of the rows there were between $2$ and $32$ clusters, one of them always with more than $97\%$ of the stars. With accidental splits undone there are $44$ clusters, whatever the order, and the largest has $553$ stars. The cores of the eight star clusters now lie in eight different clusters, each of them complete.

This does not hinge on the parameters. We repeated the analysis for $k=5$, $10$, $15$, $20$ and for five limits of brightness, which leave between $79{,}217$ and $377{,}899$ stars, and counted the star clusters that are found in a strict sense: a reported cluster contains most of the core and is itself concentrated there (Appendix~\ref{app:details}). In $15$ of the $20$ cases HDBSCAN finds \emph{none}, because one cluster swallows them all. The repaired version finds between six and eight in $17$ cases. In the other three, which have few stars and a large $k$, excess of mass selection prefers one large region around the Sun. That region is a real density peak, since faint stars are seen only when they are near, and the repair does not change what the selection prefers. The star clusters are still there as leaves. If the leaves of the cleaned tree are taken as clusters, between six and eight are found in all $20$ cases, among only $10$ to $44$ clusters. The leaves of the original tree contain most of them as well, but hidden among up to $5{,}237$ clusters.

The example also shows when not to rely on a single number. Here Corollary~\ref{cor:one} gives a minimum cluster size of $282$, because the largest accidental group has $281$ stars. This is more than most of the star clusters have, and with it only two of the eight are found.

\subsection{Embeddings of images and text}\label{sec:embeddings}

In machine learning HDBSCAN is mostly run on embeddings. We took eight labelled collections: CIFAR-10 in DINOv2 and in CLIP features, CIFAR-100 in DINOv2 features, and five text collections. Each was reduced to five dimensions with UMAP, with the settings that \pkg{BERTopic} uses, and then subsampled, so that only the sample size changes. Agreement with the known classes is measured by the adjusted Rand index (ARI), with noise as a class of its own.

\begin{table}[t]
\centering\footnotesize
\setlength{\tabcolsep}{2.1pt}
\begin{tabular}{@{}l@{\hspace{5pt}}rr@{\hspace{7pt}}rr@{\hspace{7pt}}rr@{\hspace{7pt}}rr@{\hspace{7pt}}rr@{\hspace{7pt}}rr@{\hspace{7pt}}rr@{}}
\toprule
& & & \multicolumn{2}{c@{\hspace{7pt}}}{default} & \multicolumn{2}{c@{\hspace{7pt}}}{with size} & \multicolumn{2}{c@{\hspace{7pt}}}{\pkg{BERTopic}} & \multicolumn{2}{c@{\hspace{7pt}}}{with size} & \multicolumn{2}{c@{\hspace{7pt}}}{} & \multicolumn{2}{c@{}}{$\frac13$ class size}\\
& & & \multicolumn{2}{c@{\hspace{7pt}}}{$(5,5)$} & \multicolumn{2}{c@{\hspace{7pt}}}{from tree} & \multicolumn{2}{c@{\hspace{7pt}}}{$(10,10)$} & \multicolumn{2}{c@{\hspace{7pt}}}{from tree} & \multicolumn{2}{c@{\hspace{7pt}}}{\pkg{PLSCAN}} & \multicolumn{2}{c@{}}{(uses labels)}\\
data & $n$ & classes & \# & ARI & \# & ARI & \# & ARI & \# & ARI & \# & ARI & \# & ARI\\
\midrule
CIFAR-10, DINOv2 & 60{,}000 & 10 & 900 & 0.13 & 24 & 0.80 & 451 & 0.06 & 65 & 0.53 & 10 & \textbf{0.98} & 11 & 0.96\\
CIFAR-10, CLIP & 60{,}000 & 10 & 124 & 0.84 & 10 & \textbf{0.94} & 59 & 0.79 & 10 & \textbf{0.94} & 10 & \textbf{0.94} & 10 & 0.94\\
CIFAR-100, DINOv2 & 60{,}000 & 100 & 825 & 0.10 & 115 & 0.55 & 462 & 0.13 & 107 & \textbf{0.58} & 124 & 0.43 & 97 & 0.58\\
Reddit & 25{,}000 & 40 & 444 & 0.11 & 37 & \textbf{0.34} & 185 & 0.20 & 34 & \textbf{0.34} & 33 & 0.31 & 33 & 0.31\\
DBpedia, level 3 & 29{,}867 & 211 & 621 & 0.07 & 41 & \textbf{0.15} & 379 & 0.10 & 34 & \textbf{0.15} & 160 & 0.10 & 156 & 0.09\\
arXiv titles & 25{,}000 & 12 & 565 & 0.00 & 22 & 0.16 & 214 & 0.03 & 14 & \textbf{0.22} & 7 & \textbf{0.22} & 8 & 0.25\\
MASSIVE, intents & 16{,}515 & 59 & 454 & 0.08 & 40 & \textbf{0.41} & 216 & 0.15 & 38 & 0.38 & 36 & 0.36 & 58 & 0.35\\
CLINC150 & 22{,}500 & 150 & 634 & 0.12 & 105 & \textbf{0.58} & 404 & 0.20 & 105 & 0.57 & 162 & 0.50 & 159 & 0.58\\
\midrule
mean & & & & 0.18 & & 0.49 & & 0.21 & & 0.46 & & 0.48 & & 0.51\\
\bottomrule
\end{tabular}
\caption{Full data sets: number of clusters and adjusted Rand index (ARI) against the known classes. ``With size from tree'' is the unmodified algorithm with the same \code{min\_samples} and the \code{min\_cluster\_size} of Corollary~\ref{cor:one}. The last column sets \code{min\_cluster\_size} to a third of the median class size, with $\code{min\_samples}=15$, and is given for orientation because it uses the labels. Best value without labels in bold.}
\label{tab:real}
\end{table}

\begin{figure}[t]
\centering
\includegraphics{figures/fig-real}
\caption{Embeddings of real data, subsampled from a fixed UMAP embedding. \emph{Top:} number of clusters. \emph{Bottom:} adjusted Rand index against the known classes. ``Size from the tree'' is unmodified HDBSCAN with the \code{min\_cluster\_size} of Corollary~\ref{cor:one}. Means over 10, 10, 5, 3 and 1 subsamples.}
\label{fig:real}
\end{figure}

\paragraph{The default gets worse with every added point.} In the DINOv2 embedding of CIFAR-10, which has ten classes that are almost perfectly separated, the default reports $31$ clusters for $1{,}000$ images and $900$ for all $60{,}000$. The ARI falls from $0.68$ to $0.13$ (Figure~\ref{fig:real}). In all eight collections the full data give many more clusters than classes. The start value of \pkg{BERTopic}, $10$, postpones this only a little.

\paragraph{One number from the tree.} Corollary~\ref{cor:one} turns the same fitted tree into a value for \code{min\_cluster\_size}. Table~\ref{tab:real} shows the effect of using it in the unmodified algorithm. The average ARI rises from $0.18$ to $0.49$, and from $0.21$ to $0.46$ for the start value of \pkg{BERTopic}. No label was used, and nothing was tuned. This is close to what one gets by setting the size to a third of the median class size, which requires knowing the classes, and on a par with \pkg{PLSCAN} \citep{bot2025}, a recent method with the same aim. In small samples with many small classes the size from the tree is too cautious. With $1{,}000$ points the default is still the best choice ($0.46$ against $0.31$), and averaged over all sample sizes in the figure \pkg{PLSCAN} is ahead with 0.49%
\unskip\ against 0.43%
\unskip.

\paragraph{Not every extra cluster is noise.} The rule itself, which removes only what noise can explain, leaves $208$ clusters in the DINOv2 embedding of CIFAR-10 for $k=15$. These splits are significant. More data resolve finer structure, and a UMAP embedding has plenty of it inside each class. Statistics can say whether a valley is real. Whether it matters depends on the question, and that is what \code{min\_cluster\_size} is for. This is why the advice for embeddings is to choose a size, by knowledge of the groups or from the tree.

\paragraph{Does the threshold work on embeddings?} UMAP moves points towards their neighbours, and the result is not an independent sample. As a control we sent data without any structure through the same pipeline: a standard Gaussian in 20 dimensions, and Gaussians with the within-class covariance of the CIFAR-10 and Reddit features. The unmodified algorithm reported between $2$ and $1{,}223$ clusters in every one of these $72$ data sets. The rule was mistaken in none of them for $k=10$, in one for $k=15$ and in $15$ for $k=5$. So on embeddings we recommend $k\ge10$.%

\subsection{Cost}

The repair reads the tree once. For $100{,}000$ points in the plane, clustering with the exact tree took $2.9$ seconds and the repair $0.8$ seconds; for a million points, $148$ and $7.1$ seconds. If the model has the default tree, the search for shorter connections is added. The repair then took $0.8$ and $20$ seconds.%

\section{Related Work}\label{sec:related}

\paragraph{Cluster trees.} The idea that clusters are components of density level sets goes back to \citet{hartigan1975}, who also showed that single linkage does not estimate them consistently in more than one dimension \citep{hartigan1981}. \citet{chaudhuri2014} proved that a robust variant of single linkage is consistent for $k\gtrsim d\log n$ if points may be joined over $\sqrt2$ times the radius at which they become core. The tree underlying HDBSCAN uses the factor $1$. For this factor their bound is of order $2^d\,d\log n$, which in a fixed dimension is still of order $\log n$; whether $d\log n$ is enough they leave open. \citet{wang2019} found optimal rates for smooth densities, and \citet{eldridge2015} a stronger notion of convergence that also controls spurious splits. These results concern the tree. We study what happens when a flat clustering is extracted from it, and there the picture is different: a tree that is accurate in all these senses may still give a completely wrong answer. We are not aware of earlier results on the consistency, or inconsistency, of excess of mass selection in HDBSCAN. Excess of mass itself was introduced as a test statistic for modes by \citet{muller1991}. \citet{rolle2024} propose another pipeline, in which the radius and $k$ vary together and a flattening based on persistence takes the place of excess of mass. They prove that both steps are stable under perturbations of the data and that the hierarchy is consistent. Which clusters excess of mass selects is a different question.

\paragraph{Removing spurious branches.} Several authors prune cluster trees. \citet{kpotufe2011} and \citet{chaudhuri2014} reconnect components that merge at a slightly lower level, and \citet{kim2016} use bootstrap confidence bands. They show that the pruned tree is right. \pkg{ToMATo} \citep{chazal2013} merges modes of low prominence, and \pkg{AuToMATo} \citep{huber2024} sets its threshold by a bootstrap. The closest relatives of our rule compare a valley with the lower of its two peaks on a logarithmic scale and allow for an error of order $1/\sqrt k$. \citet{burman2009} introduced such a test for two candidate modes. Their statistic is proportional to $\sqrt k$ times the logarithm of a ratio of nearest-neighbour densities, and it is compared with a normal quantile at each point between the modes separately; a second test treats the whole line between the modes at once. \pkg{SigMA} \citep{ratzenbock2023} applies this test once to each valley between neighbouring modes of a star catalogue. The density peak method of \citet{derrico2021} merges two peaks if the logarithm of the ratio is less than $Z$ times the sum of the estimated errors at the peak and at the saddle, where the user chooses $Z$. Our rule uses the same kind of ratio. What we add is a threshold that is proved to be right for all splits simultaneously, including the constant; the proof that it repairs the selection, which is the step that fails; and the fact that all this can be read off a fitted HDBSCAN model. The \pkg{hdbscan} package contains a similar step with a difference in place of the ratio and without a recommendation for its size (Section~\ref{sec:fix}). \citet{hunt2023} test every cluster that HDBSCAN reports against the stars around it. A test after the selection can remove false clusters, but it cannot bring back a real cluster that was never selected.

\paragraph{Choosing the parameters.} Discarding branches with few points, as \code{min\_cluster\_size} does, is known as runt pruning \citep{stuetzle2003,stuetzle2010}. \citet{chaudhuri2014} noted that its consistency had not been established. The documentation of \pkg{hdbscan} and \pkg{BERTopic} gives qualitative advice on the size. \citet{neto2021} compute the hierarchies for many values of \code{min\_samples} at once, and \citet{coutinho2026} studies how often and why the result changes when both parameters rise by one step. \pkg{FOSC-X} \citep{simpson2026} can limit the number of clusters in the selection step. \pkg{PLSCAN} \citep{bot2025} follows the leaves of the tree over all minimum cluster sizes and selects the size at which they are most persistent. It is a different algorithm with the same aim as Corollary~\ref{cor:one}; Section~\ref{sec:embeddings} compares them. \citet{malzer2020} add a distance threshold below which clusters are not split.

\paragraph{Large-sample behaviour of popular methods.} That a widely used method can converge to something uninformative has precedents. \citet{vonluxburg2014} showed that commute distances on large neighbourhood graphs depend only on the degrees of the two end points, and $k$-means is known to converge to the optimum of its population objective \citep{pollard1981}, whatever this means for the data. For HDBSCAN with fixed parameters, the limit does not involve the distribution at all.

\section{Limitations}\label{sec:limits}

\paragraph{Asymptotic statements.} The theorems describe limits. Theorem~\ref{thm:fragments} says that every sample shatters eventually, but not when. In Theorem~\ref{thm:price} the exponent $4/(d+4)$ comes from the neighbourhoods of critical points. In samples of a size that we could run, accidents on the slopes of the density still matter, and the number of neighbours that HDBSCAN needs grows a little more slowly (Section~\ref{sec:map}). The theorem also counts a single extra cluster of a few points as a failure.

\paragraph{The target.} All results compare HDBSCAN with its own selection rule applied to the true density. If this rule reports two peaks as one cluster, so does the repaired version, as in three of the runs in Section~\ref{sec:stars}. The repair removes noise. It does not change the objective. Whoever wants every peak can take the leaves of the cleaned tree.

\paragraph{Independence and dimension.} Apart from Theorem~\ref{thm:fragments}, which needs no condition on the density, our theorems assume independent points from a smooth density on $\R^d$. Points in a UMAP embedding are neither independent nor spread over all coordinates. We replace $d$ by an estimate of the local dimension and raise the threshold where clusters are thin, and the control experiment in Section~\ref{sec:embeddings} suggests that this is adequate for $k\ge10$. But it is an observation and not a theorem, and clusters that are thick in one part and thin in another need a larger $k$ (Appendix~\ref{app:details}). Nor does the theory cover exact copies of a point, which occur when values are rounded: a large enough group of copies has infinite density. The software caps these densities at the largest finite one and warns the user.

\paragraph{Resolution.} Equation~\eqref{eq:resolution} is a limit for every method that looks at $k$ neighbours. With $k=5$ and a large sample only very deep valleys can be told from noise, and the rule will merge groups that a human would separate. The remedy is a larger $k$, and the price of a larger $k$ is that groups of fewer than $k$ points disappear.

\paragraph{Borders.} Apart from Theorem~\ref{thm:fragments}, the densities in our theorems are positive and smooth on the whole space. At a sharp edge of the distribution a group can break off more easily, since it needs a gap on one side only. In our simulations the threshold also held for uniform distributions on a square or cube.

\acks{The author received no funding for this work and declares no competing interests.

This work has made use of data from the European Space Agency (ESA) mission \emph{Gaia} (\url{https://www.cosmos.esa.int/gaia}), processed by the \emph{Gaia} Data Processing and Analysis Consortium (DPAC, \url{https://www.cosmos.esa.int/web/gaia/dpac/consortium}). Funding for the DPAC has been provided by national institutions, in particular the institutions participating in the \emph{Gaia} Multilateral Agreement.

 This work was carried out with AI systems in a multi-agent environment that was set up and directed by the author. Most of the theorems and a first version of their proofs were found by groups of agents running Claude Opus~5.6 and Claude Fable~5.2 (Anthropic) and GPT~Astra~6.3 (OpenAI). Claude Opus~5.6 selected the results presented here, reworked the proofs, in particular the lower bound in Theorem~\ref{thm:price}, ran all experiments, wrote the software, and drafted the text. The author is responsible for the content.}

\newpage
\appendix
\section{Notation and Shared Tools}\label{app:tools}

Write $P$ for the law with density $f$, $B(x,r)$ for the closed ball, and
\[
  p_r(x)=P(B(x,r)),\qquad N(x,r)=\#\set{i:X_i\in B(x,r)},\qquad R=(k/n)^{1/d}.
\]
A sample point $X_i$ is core at radius $r$ if and only if $N(X_i,r)\ge k+1$. A component of $G_h$ with at least $m$ points is called \emph{large enough}. The letters $c,C$ denote positive constants that depend only on $d$, $f$ and the constant $B$ in $m\le Bk$; they may change from line to line. ``With high probability'' means with probability tending to one. Radii in \eqref{eq:radius} satisfy $r_h=R\,(v_dh)^{-1/d}$.

We often replace the sample by a Poisson process with intensity $nf$. Its restrictions to disjoint sets are independent.

\begin{lemma}[From Poisson to fixed sample size]\label{lem:poisson}
Let $A\subset\R^d$ with $P(A)\le1-c_0$, and let $\mathcal E$ be an event that depends only on the points in $A$. Write $\P_n$ and $\P_{\mathrm{Po}}$ for its probability under the sample and under the Poisson process.
Then $\P_n(\mathcal E)\le C(c_0)\,\P_{\mathrm{Po}}(\mathcal E)$. If $\P_{\mathrm{Po}}(\mathcal E)\ge\eps$ then $\P_n(\mathcal E)\ge c(\eps,c_0)>0$ for all large $n$. For any event, without a condition on $A$, $\P_n(\mathcal E)\le C\sqrt n\,\P_{\mathrm{Po}}(\mathcal E)$.
\end{lemma}
\begin{proof}
Given that $A$ contains $j$ points, both models place them independently from the same law. The ratio of the probabilities of $j$ points in $A$ is $\P(\operatorname{Po}(n(1-P(A)))=n-j)\,/\,\P(\operatorname{Po}(n)=n)$. This is at most $C(1-P(A))^{-1/2}$, and it is at least $c(K)$ when $\abs{j-nP(A)}\le K\sqrt n$. Choose $K$ so that under the Poisson law the count in $A$ is this close to its mean with probability at least $1-\eps/2$. The last claim is $\P_{\mathrm{Po}}(\mathcal E)\ge\P(\operatorname{Po}(n)=n)\,\P_n(\mathcal E)$.
\end{proof}

\subsection{Counts in balls}

\begin{lemma}\label{lem:counts}
Let $W$ be a ball with $nP(W)\le C_1k$, and let $\cS$ be a family of subsets of $W$, each of them a ball or a difference of two balls, with $nP(S)\le\sigma^2k$ for all $S\in\cS$, where $0<\sigma\le C_1$. Put $\ell=\log\bigl((2C_1+2)/\sigma\bigr)$. Then for all $s>0$, both for the sample and for the Poisson process,
\[
  \P\Bigl(\sup_{S\in\cS}\abs{N(S)-nP(S)}\ge C\bigl(\sigma\sqrt{k\ell}+\ell\bigr)+s\Bigr)\le C\exp\Bigl(-c\min\Bigl\{\frac{s^2}{\sigma^2k},\,s\Bigr\}\Bigr).
\]
\end{lemma}
\begin{proof}
Condition on the number of points in $W$. They are then independent, and the sets in $\cS$ form a class of bounded Vapnik--Chervonenkis dimension whose members have probability at most $\min\set{1,\sigma^2k/(nP(W))}$ relative to $W$; the number of points in $W$ times this is at most of order $\sigma^2k$. The maximal inequality for such classes \citep{gine2001} bounds the expected supremum by $C(\sigma\sqrt{k\ell}+\ell)$, and the concentration inequality of \citet{talagrand1996}, in the form of \citet{bousquet2002}, gives the tail. The number of points in $W$ is concentrated by Bernstein's inequality.
\end{proof}

With $\sigma$ of constant order this says that, for every ball $Q$ of radius $R$ in a fixed compact set and $1\le s\le C_0\sqrt k$,
\begin{equation}\label{eq:window}
  \P\Bigl(\sup_{y\in Q,\;cR\le r\le CR}\abs{N(y,r)-np_r(y)}\ge C's\sqrt k\Bigr)\le C'e^{-s^2}.
\end{equation}

\subsection{Going around bad cells}\label{app:cells}

Divide $\R^d$ into cubes of side $\alpha$, called cells. Two cells are \emph{adjacent} if they share a face, and \emph{$*$-adjacent} if they share at least a corner. Distances and diameters of sets of cells are measured in units of $\alpha$. Let $K$ be a finite $*$-connected set of cells. Its complement has one infinite component with respect to adjacency. Let $\hull K$ be the complement of that component, that is, $K$ with its holes filled, and let $\partial K$ be the set of cells outside $\hull K$ that are $*$-adjacent to $K$.

\begin{lemma}[\citealp{kesten1986}; \citealp{timar2013}]\label{lem:boundary}
If $d\ge2$, then $\partial K$ is connected with respect to adjacency.
\end{lemma}

\begin{lemma}[Going around]\label{lem:around}
Let some cells be bad and the others good, and let $\Gamma$ be a path of adjacent cells. Suppose that every $*$-connected component $K$ of the set of bad cells with $\hull K\cap\Gamma\neq\emptyset$ is finite. If the end cells of $\Gamma$ lie in no $\hull K$, they are joined by a path of good cells contained in $\Gamma\cup\bigcup\set{\partial K:\hull K\cap\Gamma\ne\emptyset}$.
\end{lemma}
\begin{proof}
Two sets $\hull K$, $\hull K'$ are disjoint or nested, so it is enough to go around the maximal ones, one after another. A cell outside $\hull K$ that is adjacent to $\hull K$ is adjacent to $K$, hence lies in $\partial K$. So $\Gamma$ enters and leaves $\hull K$ through cells of $\partial K$, and Lemma~\ref{lem:boundary} joins them inside $\partial K$. A bad cell $*$-adjacent to $K$ would belong to $K$, so $\partial K$ consists of good cells.
\end{proof}

\begin{lemma}[Bad cells do not chain]\label{lem:peierls}
Let each cell of a finite region be bad with probability at most $q$, and let these events be independent for any family of cells at pairwise distance more than $b$. There is a constant $C_b$ such that, if $q'=C_b\,q^{1/C_b}\le\frac12$:
\begin{enumerate}[label=(\roman*)]
\item for every cell $x$ and $J\ge1$, the probability that there is a $*$-connected set $K$ of bad cells with $x\in\hull K$ and with diameter at least $J-1$ is at most $C_b\,q'^{\,J}$;
\item the probability that the region contains a $*$-connected set of at least $J$ bad cells is at most $q'^{\,J}$ times the number of its cells.
\end{enumerate}
\end{lemma}
\begin{proof}
At most $C^J$ sets of $J$ cells are $*$-connected and contain a given cell, and each contains $J/C$ cells at pairwise distance more than $b$. This proves (ii). In (i), if $K$ has diameter $J'-1$ then it contains a cell within distance $J'$ of $x$ and a $*$-connected set of at least $J'/2$ cells through it. Sum $C(J')^d(Cq^{1/C})^{J'}$ over $J'\ge J$.
\end{proof}

\subsection{The graph follows the density}

Fix $h_0>0$. For levels $h\ge h_0$ all relevant radii satisfy $r_h\le CR$.

\begin{lemma}[Sandwich]\label{lem:sandwich}
Let $f$ be regular and $\log n\ll k\ll n$. There is a sequence $\delta_n=C\bigl(\sqrt{\log n/k}+R^2\bigr)\to0$ such that \whp, for all $h\ge h_0$ simultaneously,
\begin{enumerate}[label=(\roman*)]
\item a sample point with $f(X_i)\ge(1+\delta_n)h$ is core at level $h$, and a point that is core at level $h$ has $f(X_i)\ge(1-\delta_n)h$;
\item all sample points in one component of $\set{f\ge(1+\delta_n)h}$ lie in one component of $G_h$;
\item all points of one component of $G_h$ lie in one component of $\set{f\ge(1-\delta_n)h}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Since $f\to0$ at infinity and $r_h\le CR\to0$, only points of a fixed compact set can be core at a level $h\ge h_0$, and there $p_r(x)=v_dr^d(f(x)+O(r^2))$ because the linear term cancels over the ball. By Chernoff's bound and a union bound over the sample points and a polynomially fine net of radii, $\abs{N(X_i,r)-1-np_r(X_i)}\le C\sqrt{k\log n}$ for all $i$ and all $r\le CR$. This proves (i), with room to spare if the constant in $\delta_n$ is large.

For (ii), join two sample points by a path in the component and choose points $z_1,z_2,\dots$ on it with steps of at most $r_h/8$. The half ball $\set{y:\abs{y-z_j}\le r_h/4,\ \nabla f(z_j)\cdot(y-z_j)\ge0}$ has probability at least $ck/n$, and $f\ge f(z_j)-CR^2$ on it. Half balls form a class of bounded dimension and $k\gg\log n$, so \whp\ each of them contains a sample point. By (i) these points are core. Consecutive ones are at distance at most $\frac58r_h$.

For (iii), let $x,y$ be adjacent in $G_h$. By (i), $f\ge(1-\frac12\delta_n)h$ at both. On the segment between them $f$ is at least the smaller of the two values minus $Cr_h^2$.
\end{proof}

\subsection{Far from the origin}

\begin{lemma}[Moving inwards]\label{lem:inwards}
Let $f$ be positive and satisfy \eqref{eq:tails}. There are $T\ge t_0$ and $c_1,c_2>0$ with the following properties. Let $\abs x\ge T$, $r>0$, $p_r(x)\le c_1$ and $u=r\,w(\abs x)/\abs x$. Then $p_{2r}(x)\ge(1+c_2)\,p_r(x)$, and there is a measurable set $D\subset B(x,r)$ with $P(D)\ge c_2\,p_r(x)$ and
\[
  p_r(y)\ge\bigl(1+c_2\min\set{1,u}\bigr)\,p_r(x)\quad\text{for all }y\in D.
\]
\end{lemma}
\begin{proof}
Write $t=\abs x$ and $\hat z=z/\abs z$. If $t-r\le2t_0$ then $B(x,r)$ contains a unit ball near the origin, which is excluded when $c_1$ is small; so $B(x,r)$ stays outside $B(0,2t_0)$. Choose small constants $\eta,\delta$ with $2\delta+\eta<a/(2A)$. If $\abs z\ge t_0$, $\abs{\hat z-\hat x}\le2\delta$ and $\abs v\le\eta$, then \eqref{eq:tails} gives
\begin{equation}\label{eq:climb-tail}
  \nabla\log f(z)\cdot(-\hat x+v)\ge\frac{a\,w(\abs z)}{2\abs z}.
\end{equation}
Let $M$ be a large and $\theta$ a small constant.

\step{Case 1: $u\ge M$.} Let $D=\set{y\in B(x,r):f(y)\ge p_r(x)/(2v_dr^d)}$. Then $P(D)\ge\frac12p_r(x)$. Let $y\in D$. If $\abs y\le r/2$, then $B(y,r)\supset B(0,r/2)$ and $r\ge\frac23t$, so $p_r(y)\ge P(B(0,T/3))\ge2c_1\ge2p_r(x)$ once $T$ is large and $c_1$ small. Otherwise $t/3\le\abs y\le2t$. For a small constant $\gamma$, integrate \eqref{eq:climb-tail}, with $y$ in place of $x$, along the segments from $y$ to $y+\gamma r(-\hat y+v)$, $\abs v\le\eta$. This gives $f\ge e^{cu}f(y)$ on a ball of radius $\eta\gamma r$ inside $B(y,r)$, so $p_r(y)\ge c\,e^{cu}p_r(x)\ge2p_r(x)$ if $M$ is large.

\step{Case 2: $u<M$ and $r\le\theta t$.} On $B(x,2r)$ the function $\log f$ varies by at most $Cu\le CM$. Let $D=B(x-\frac r2\hat x,\frac{\eta r}2)$; then $P(D)\ge c\,p_r(x)$. For $y\in D$ translate the whole ball $B(x,r)$ by $y-x$. By \eqref{eq:climb-tail}, $\log f$ increases by at least $cu$ at every point, so $p_r(y)\ge e^{cu}p_r(x)$.

\step{Case 3: $u<M$ and $r>\theta t$.} Now $w(t)\le M/\theta$, so $\abs{\nabla\log f(z)}\le C/t$ for $ct\le\abs z\le2t$. Suppose first that $t-r\ge r/8$. Then $f$ has bounded ratios on $B(x,r)$. Put $\beta=r/(4t)$ and $D=B((1-\beta)x,\frac12\beta r)$, which has $P(D)\ge c\,p_r(x)$. For $y\in D$ we have $(1-\beta)B(x,r)\subset B(y,r)$, and integrating the left inequality in \eqref{eq:tails} along rays gives $(1-\beta)^df((1-\beta)z)\ge(1-\beta)^{-a}f(z)$. Hence $p_r(y)\ge(1-\beta)^{-a}p_r(x)$, a fixed gain. If $t-r<r/8$, let $D=B(x,r)\cap B(0,r/2)$. For $y\in D$, $p_r(y)\ge P(B(0,r/2))\ge2p_r(x)$ as in Case 1. The set $D$ contains a ball of radius $r/16$ around $\frac r4\hat x$, on which $f$ is at least $c$ times its value at any point of $B(x,r)\setminus D$, because the segments joining them stay at distance at least $cr$ from the origin. So $P(D)\ge c\,p_r(x)$.

\step{Doubling.} If $u<M$ and $r\le\theta t$, then $f$ has bounded ratios on $B(x,2r)$ and the claim follows by comparing volumes. Otherwise put $\beta=r/(4t)$. Then $(1-\beta)B(x,r)\subset B(x,2r)$, and integrating \eqref{eq:tails} along rays shows that the map $z\mapsto(1-\beta)z$ multiplies mass by at least $(1-\beta)^{-a}\ge1+c$ if $r>\theta t$, and by at least $\exp(c\beta w(t))=\exp(cu/4)$ if $u\ge M$ and $r\le\theta t$.
\end{proof}

\begin{lemma}[The trunk]\label{lem:trunk}
Let $f$ be regular, $\log n\ll k\ll n$, and $\delta'_n=C'\sqrt{\log n/k}$ with $C'$ large. There is $h_0>0$ such that \whp, for every $0<h\le h_0$, one component of $G_h$, the \emph{trunk}, contains all sample points in $B(0,T)$ and all sample points $x$ with $np_{r_h}(x)\ge(1+\delta'_n)k$. If moreover $k\ge cn^{4/(d+4)}$ for some $c>0$, then $G_h$ has no other component for $0<h\le h_0$.
\end{lemma}
\begin{proof}
For a sample point $x$ let $b_\pm(x)$ be the radii with $np_{b_\pm(x)}(x)=(1\pm\delta'_n)k$. Given $x$, the counts in the balls of radius $b_\pm(x)$ are binomial, so by Chernoff's bound \whp\ every sample point $x$ is core at radius $b_+(x)$ and not core at any radius below $b_-(x)$.

Choose $h_0$ with $f\ge4h_0$ on $B(0,T+1)$. For $h\le h_0$ the sample points in $B(0,T)$ are core and, by a covering argument, connected to each other. Let $x\notin B(0,T)$ be a sample point. Lemma~\ref{lem:inwards} at radius $b_+(x)$ gives a set $D$ that depends only on $x$ and has probability at least $ck/n$, so \whp\ every such set contains another sample point $y$. Then $p_{b_+(x)}(y)>p_{b_+(x)}(x)$, that is, $b_+(y)<b_+(x)$. At every radius $r\ge b_+(x)$ both points are core, and they are adjacent. Following such steps we reach $B(0,T)$, because $b_+$ strictly decreases. This proves the first claim, for all $h\le h_0$ at once.

Now let $k\ge cn^{4/(d+4)}$. Then $\delta'_n\ll R$. Let $x\notin B(0,T)$ and $b=b_-(x)$. Since $f$ is bounded, $b\ge cR$. By \eqref{eq:tails}, $f(y)\le C\abs y^{-d-a}$. If $b\le\abs x/2$ it follows that $cR^d\le p_b(x)\le Cb^d\abs x^{-d-a}$, so
\[
  \frac{b\,w(\abs x)}{\abs x}\ge\frac b{\abs x}\ge c\,b\,(R/b)^{d/(d+a)}=c\,b^{a/(d+a)}R^{d/(d+a)}\ge c'R .
\]
If $b>\abs x/2$ the left side is at least $\frac12$. So Lemma~\ref{lem:inwards} at radius $b$ gives, \whp\ for all such $x$, a sample point $y\in B(x,b)$ with $np_b(y)\ge(1+c\min\set{1,R})(1-\delta'_n)k\ge(1+\delta'_n)k$. If $x$ is core at a level $h\le h_0$, then $r_h\ge b$, so $y$ is adjacent to $x$ and lies in the trunk.
\end{proof}

\subsection{From the tree to the clusters}

By Morse theory \citep{milnor1963} the components of $\set{f>h}$ change only when $h$ passes a critical value. Every component contains a mode, and a component can break only at a saddle whose Hessian has exactly one positive eigenvalue. By condition (a) of Definition~\ref{def:regular} it then breaks into two, and no other component breaks at this level. We call these saddles \emph{splitting saddles}. If several saddles of the same height cut the component together, take any one of them. For two modes $p\neq p'$ let $v(p,p')$ be the supremum of the levels $s$ such that $p$ and $p'$ lie in one component of $\set{f\ge s}$. It is the value of a splitting saddle, and it is smaller than $f(p)$ and $f(p')$.

The next lemma turns statements about splits into statements about clusters. It covers HDBSCAN itself as well as the version in which some splits are undone. To \emph{remove} a child of a split at level $h$ means that its points fall out as noise at level $h$. If only one child is left, it continues the identity of its parent, and the split is \emph{undone}. For a child $b$, $\peak(b)$ denotes the highest level at which $b$ still contains a component with at least $k$ points, or $0$ if there is none.

Let $\delta_n$ be a sequence tending to zero that is at least as large as the one in Lemma~\ref{lem:sandwich}. At level $h$ call a mode $p$ \emph{high} if $f(p)\ge(1+2\delta_n)h$ and \emph{low} otherwise. Call a sample point \emph{deep} at level $h$ if it lies in a component of $\set{f\ge(1+\delta_n)h}$ that contains a high mode. Suppose that for each level $h\ge h_0$ and each low mode $p$ there is a set $M_p$ of sample points, its \emph{marker}, which is either empty or contained in a single component of $G_h$, and lies within distance $o(1)$ of $p$.

\begin{lemma}[True splits suffice]\label{lem:transfer}
Let $f$ be regular, $\log n\ll k\ll n$, and let $m$ be an integer, possibly depending on the sample, with $m/n\to0$ in probability. Let $\cT_n$ be the condensed tree after removing some children of splits, never all children of the same split, and suppose that \whp
\begin{enumerate}[label=(\alph*)]
\item $\cT_n$ has no split at a level $h\le h_0$;
\item if $\cT_n$ has a split at a level $h>h_0$, then for levels $h'>h$ close to $h$ every remaining child contains a point that is deep at level $h'$ or the non-empty marker of a low mode;
\item every child $b$ that was removed from a split at level $h$ has $\peak(b)<(1+\eps_n)h$, where $\eps_n\to0$.
\end{enumerate}
Then \whp\ the splits of $\cT_n$ correspond one to one to the splits of the tree of $f$, with the same ancestors, and excess of mass selection on $\cT_n$ gives $D_n\to0$ in probability.
\end{lemma}
\begin{proof}
\step{Every split is a true one.} Let $b_1\ne b_2$ be children of a split of $\cT_n$ at level $h>h_0$, and $h'>h$ close to $h$. Assign to $b_j$ a mode $p_j$: a high mode in the component of $\set{f\ge(1+\delta_n)h'}$ of a deep point of $b_j$, or the low mode whose marker $b_j$ contains.

If $p_1=p_2$ is high, the two deep points lie in one component of $\set{f\ge(1+\delta_n)h'}$, hence in one component of $G_{h'}$ by Lemma~\ref{lem:sandwich}(ii). If $p_1=p_2$ is low, $b_1$ and $b_2$ share a marker. Both are impossible, so $p_1\ne p_2$. Suppose $v(p_1,p_2)\ge(1+2\delta_n)h'$. Then $p_1$ and $p_2$ are both high, and lie in one component of $\set{f\ge(1+\delta_n)h'}$; again $b_1=b_2$, which is impossible. On the other hand $b_1$ and $b_2$ were in one component of $G_h$, so $v(p_1,p_2)\ge(1-o(1))h$ by Lemma~\ref{lem:sandwich}(iii). Hence $v(p_1,p_2)=(1+o(1))h$. Write $s$ for the splitting saddle at this level.

There are finitely many critical values, so for large $n$ the values $f(p_1)$ and $f(p_2)$ exceed $f(s)$ by a fixed amount and both modes are high. Let $V_1(s)$ and $V_2(s)$ be the parts above level $f(s)+\eps$ of the two components into which $\set{f>h}$ breaks at $s$, where $\eps$ is fixed and so small that there is no critical value in $(f(s),f(s)+\eps]$. Both are connected, and after renumbering $p_j\in V_j(s)$. By Lemma~\ref{lem:sandwich}(ii), $b_j$ contains all sample points of $V_j(s)$.

\step{Every true split occurs exactly once.} Sample points of $V_1(s)$ and $V_2(s)$ that have been separated never meet again at a higher level. So at most one split of $\cT_n$ belongs to $s$, and the split has no third child. Conversely, by Lemma~\ref{lem:sandwich} the sample points of $V_1(s)\cup V_2(s)$ are together at level $(1-o(1))f(s)$ and not at level $(1+o(1))f(s)$, while those of each $V_j(s)$ stay together up to level $f(s)+\eps/2$. Each of these sets has at least $cn\ge\max\set{k,m}$ points. At the level where they separate there is therefore a split in the condensed tree, and by (c) neither of the two children was removed. By (c) also, the branch that contains $V_1(s)\cup V_2(s)$ was not removed at an earlier level. So the splits of $\cT_n$ correspond one to one to the splits of the population tree, and the sets $V_j(s)$ show that ancestors correspond to ancestors.

\step{Stabilities converge.} Let $b$ be a cluster of the population tree and $\wht b$ the corresponding cluster of $\cT_n$. Let $h$ be a level that is not a critical value at which $b$ is alive, and let $V$ be the component of $\set{f>h}$ that represents it. For small $\eps$ the set $V^+=V\cap\set{f\ge h+\eps}$ is connected. Its sample points are connected in $G_{h'}$ for all $h'\le h$, they number at least $cn$, and by (c) they are never removed before level $h$; so they belong to $\wht b$ at level $h$. By Lemma~\ref{lem:sandwich}(iii), at level $h$ all points of $\wht b$ lie in the component $V^-$ of $\set{f>h-\eps}$ that contains $V$. Since $P(V^-\setminus V^+)\to0$ as $\eps\to0$, the fraction of sample points that $\wht b$ contains at level $h$ tends to $P(V)$ in probability. If $b$ has ended before level $h$, the fraction tends to zero. Levels above $2\sup f$ contain no core points. By bounded convergence $\frac1nS(\wht b)\to S(b)$.

\step{Selection.} The population tree is finite and its optimal selection is unique, so \whp\ the corresponding clusters are selected from $\cT_n$. Let $b$ be one of them, born at the saddle $s$ as the component $B_1$ of $\set{f>f(s)}$. At birth $\wht b$ contains the sample points of $V_1(s)$, none of $V_2(s)$, and lies in the component of $\set{f>f(s)-\eps}$ around $s$. Since $P(\abs{f(X)-f(s)}\le\eps)\to0$ as $\eps\to0$, the symmetric difference of $\wht b$ at birth and $\set{i:X_i\in B_1}$ has $o(n)$ points in probability. Hence $D_n\to0$.
\end{proof}

\section{Proof of Theorem~\ref{thm:fragments}}\label{app:fragments}

Here $k$ and $m$ are fixed, and $f$ is any density. All distances are multiplied by $n^{1/d}$. We write $H_\rho$ for the graph at rescaled radius $\rho$ and use $\lambda=1/\rho$ in \eqref{eq:stability}, which changes all stabilities by the same factor. Put $g=\max\set{m,k+1}$.

\subsection{Local limits}

Let $f(x)>0$ and let $x$ be a Lebesgue point of $f$; this holds for $P$-almost every $x$. Given $X_1=x$, the other rescaled points $n^{1/d}(X_j-x)$ in a bounded window converge in total variation to a homogeneous Poisson process of intensity $f(x)$: their number converges to a Poisson variable, and given their number they are independent with a density that converges in $L^1$ to the uniform one. Around two sample points the two local processes converge jointly to independent ones. We write $\Phi$ for a homogeneous Poisson process to which the origin $o$ has been added. We may therefore prove that a local event is likely for $\Phi$, for all intensities in a compact subset of $(0,\infty)$, and transfer it to a uniformly random sample point.

Fix $c>0$. An \emph{island} is a set of at least $g$ points that is a component of $H_\rho$ for every $\rho\in[c/2,c]$.

\begin{lemma}[Large components contain islands nearby]\label{lem:islands}
Let $0<c<a\le b$ and $\eps>0$. There are $L,L'$ such that with probability at least $1-\eps$ the following holds for $\Phi$ and for all $\rho\in[a,b]$: if the component of $o$ in $H_\rho$ reaches distance $L$ from $o$, it contains two islands within distance $L'$ of $o$, and $o$ is connected to them by paths of core points within distance $L'$. The constants can be chosen uniformly for intensities in a compact subset of $(0,\infty)$.
\end{lemma}
\begin{proof}
\step{Good boxes.} Partition $\R^d$ into cubes of side $20a$, with $o$ at the centre of one of them. The \emph{shell} of a box consists of its points within distance $3a$ of the boundary; the rest is its \emph{interior}. Divide the shell into cells of diameter less than $\eps_0=\frac18\min\set{a-c,c}$. Let $y_1,y_2$ be the points at depth $\ell=(a+c)/2$ and $2\ell$ below the centre of one face of the interior. Call a box \emph{good} if each cell of its shell contains at least $k+1$ points and its interior contains exactly $2g$ points, $g$ of them within $\eps_0$ of $y_1$ and $g$ within $\eps_0$ of $y_2$. A box is good with some probability $q>0$.

In a good box, for $\rho\ge a$, all points of the shell are core and connected to each other, because $d\ge2$. They are connected to the points at $y_1$, and those to the points at $y_2$, since $\ell+2\eps_0<a$. For $\rho\in[c/2,c]$ the points at $y_1$ and at $y_2$ form two islands, since $\ell-2\eps_0>c$. So a component of $H_\rho$, $\rho\ge a$, that contains a point of a good box contains the whole box and two islands.

\step{Switches.} We construct $\Phi$ in two stages. First give each box, except the one around $o$, an independent \emph{base} configuration with the law of the Poisson process conditioned on the box not being good. Then let independent switches decide, with probability $q$ each, which boxes are replaced by good ones. To replace a box, keep all points of its shell; give each cell of the shell with fewer than $k+1$ points a new number of points, drawn from the conditional law given that it is at least $k+1$, by adding independent uniform points; and redraw the interior from its conditional law. Counts in different cells are independent, so a replaced box has the law of a good box, and the result is a Poisson process.

Fix $\rho\in[a,b]$ and compare the base graph with the final graph.

(1) \emph{If the final component of $o$ contains no point of a replaced box, it is contained in the base component of $o$.} Its points belong to boxes that were not replaced. If such a point had a neighbour within distance $\rho$ in a replaced box, this neighbour would be core and would belong to the component. So its neighbours are all base points, and it is core in the base graph.

(2) \emph{If the base component of $o$ contains a point in a replaced box, so does the final component of $o$.} Follow a path in the base graph from $o$ to such a point, and let $x$ be a point of the path that is in the final component and not in a replaced box. Suppose a point $y$ within distance $\rho$ of $x$ was deleted. Then $y$ was in the interior of a replaced box, and the segment from $x$ to $y$ crosses the shell. Some point of the segment in the shell is at distance at least $a$ from $y$, so the $k+1$ points in its cell are at distance at most $\abs{x-y}-a+\eps_0<\rho$ from $x$. Then $x$ is core in the final graph and adjacent to points of a replaced box. If no such $y$ was deleted, $x$ is core in the final graph, and the next point of the path is still present. The same distinction, applied to the next point, shows that it is core as well: it belongs to a replaced box, or it is close to one, or none of its neighbours was deleted. So it is adjacent to $x$ and belongs to the final component. The distinction also shows that $o$ itself is core in the final graph. Induction along the path proves the claim.

\step{Conclusion.} Put $L'=L+2b+20\sqrt d\,a$. Suppose that for some $\rho\in[a,b]$ the final component of $o$ reaches distance $L$, but $o$ is not connected within $B(o,L+2b)$ to any point of a good box. Consider paths that start at $o$ and stop when they first leave $B(o,L)$. As in (1), all neighbours of their points are base points, so these are also paths in the base graph, and the base component reaches distance $L$ as well. Let $\rho^*$ be the smallest radius in $[a,b]$ at which it does, and $\gamma$ such a path, chosen as a function of the base configuration. It is a path at all larger radii too. It meets at least $c'L$ boxes. None of them was replaced, since otherwise the induction in (2), applied to $\gamma$, would connect $o$ within $B(o,L+2b)$ to a point of a replaced box. The switches are independent of the base configuration, so this has probability at most $(1-q)^{c'L}$. In all other cases $o$ is connected to a good box, and the two islands in this box are within distance $L'$. Finally, $q$ is a continuous positive function of the intensity.
\end{proof}

\begin{lemma}[All radii]\label{lem:allradii}
Let $i$ be a uniformly random index and $\eps>0$. There are constants $c,L',M$ such that for all large $n$, with probability at least $1-\eps$: at most $M$ sample points lie within distance $2L'$ of $X_i$, and for every $\rho$, if the component of $X_i$ in $H_\rho$ has more than $M$ points, then it contains two islands within distance $L'$ of $X_i$. For given $0<\rho_1<\rho_2$, the same holds for the single radius $\rho=\rho_2$ with islands defined by $c=\rho_1$.
\end{lemma}
\begin{proof}
Restrict to points where the density lies in a compact set $[\mu_0,\mu_1]\subset(0,\infty)$ of $P$-measure at least $1-\eps/4$, and consider $\Phi$ with such an intensity. Take $a$ so small that $o$ is core in $H_a$ with probability at most $\eps/8$, put $c=a/2$, and take $b$ so large that with probability at least $1-\eps/8$ the ball $B(o,b/2)$ contains a good box. If $o$ is not core in $H_a$, there is nothing to prove for $\rho<a$. For $\rho>b$ the point $o$ is core and adjacent to all points of the good box. For $\rho\in[a,b]$ use Lemma~\ref{lem:islands}, and take $M$ so large that at most $M$ points lie within distance $2L'$ with probability at least $1-\eps/8$; a component with more than $M$ points then reaches distance $L$. All events are local, so they transfer to the sample. For the second claim use Lemma~\ref{lem:islands} with $a=b=\rho_2$.
\end{proof}

\subsection{Large clusters are not selected}

Let $\mathcal A_K$ be the set of reported clusters that have more than $K$ points at birth, and write $\abs C$ for the number of points of $C$ at birth.

\begin{lemma}\label{lem:nolarge}
$\displaystyle\lim_{K\to\infty}\limsup_{n\to\infty}\,\E\Bigl[\frac1n\sum_{C\in\mathcal A_K}\abs C\Bigr]=0$.
\end{lemma}
\begin{proof}
\step{Step 1: stability.} For $\Lambda<\infty$ let $S_\Lambda(C)=\int_0^\Lambda\abs{C(\lambda)}\,d\lambda$. We first show that
\begin{equation}\label{eq:nolarge1}
  \lim_{K\to\infty}\limsup_{n\to\infty}\,\E\Bigl[\frac1n\sum_{C\in\mathcal A_K}S_\Lambda(C)\Bigr]=0 .
\end{equation}
Let $\eps>0$. Reported clusters are disjoint at birth, so the first $\eps$ of their lives contribute at most $\eps$. Now fix $\lambda\in(\eps,\Lambda]$ and consider the sample points that at level $\lambda$ are in a cluster $C\in\mathcal A_K$ born before $\lambda-\eps$. Let $\rho_1=1/\lambda$ and $\rho_2=1/(\lambda-\eps/2)$. Since $C$ has not split between these radii, its component in $H_{\rho_2}$ cannot contain two islands for $c=\rho_1$. By Lemma~\ref{lem:allradii}, all but a fraction $\eps$ of these points lie, in expectation, in components of $H_{\rho_2}$ with at most $M$ points, where $M=M(\lambda,\eps)$. There are at most $n/K$ clusters in $\mathcal A_K$, so there are at most $nM/K$ such points. Let $K\to\infty$, integrate over $\lambda$ by bounded convergence, and let $\eps\to0$.

\step{Step 2: size.} Let $\eps>0$ and take $c,L',M$ from Lemma~\ref{lem:allradii}. Call a point exceptional if the event in that lemma fails for it. Let $K>M$ and let $C\in\mathcal A_K$ contain a point $i$ that is not exceptional. At its birth $C$ contains two islands within distance $L'$ of $X_i$. So $C$ has split by the time the radius is $c$, and $S(C)=S_{1/c}(C)$. Each island lies in a strict descendant of $C$ that at radius $c$ consists of this island only, and remains so down to radius $c/2$. The stability of this descendant is at least $g\,(2/c-1/c)=g/c$. Different islands give different descendants, none of which contains another. Assign to each non-exceptional point of $C$ one of its islands. Points with the same island are within distance $2L'$ of each other, so there are at most $M$ of them. Since $C$ was selected, its stability is at least the sum over these descendants:
\[
  S_{1/c}(C)=S(C)\ge\frac gc\cdot\frac{\#\set{\text{non-exceptional points of }C}}M .
\]
Sum over $C\in\mathcal A_K$: the total number of points is at most the number of exceptional points plus $\frac{Mc}g\sum S_{1/c}(C)$. Apply \eqref{eq:nolarge1} with $\Lambda=1/c$, then let $\eps\to0$.
\end{proof}

\subsection{The label of a point is a local function}

For $K\ge m$ run the selection again on the same tree, but forbid all clusters with more than $K$ points at birth. Following the path from the root to a point, one sees that the label of a point changes only if it was in a reported cluster with more than $K$ points: all subtrees below clusters with at most $K$ points are unchanged. Let the \emph{record} of a point be the size of its reported cluster, or $0$ for noise, and let the \emph{$K$-record} be the same for the restricted selection.

\begin{lemma}\label{lem:local}
For each $K$ there is a probability distribution $\pi_K$ on $\set{0,m,\dots,K}$, which depends only on $(d,k,m,K)$, such that the fraction of sample points with $K$-record $j$ converges to $\pi_K(j)$ in probability.
\end{lemma}
\begin{proof}
Let $b$ be so large that with probability close to one more than $\max\set{K,k}$ points lie within distance $b/3$ of $o$. Then the component of $o$ in $H_b$ has more than $K$ points, and all clusters with at most $K$ points at birth that contain $o$ are born at radii below $b$. Such a cluster lies within distance $Kb$ of $o$. Its birth set, its later development, and the stabilities of its descendants depend on the points within distance $(K+2)b$. It is born at a radius $\rho$ at which it was joined to another piece with at least $m$ points. All distances between sample points are distinct, so any connection that appears exactly at radius $\rho$ passes through one of the two points of a single pair. Hence the other piece contains a point within distance $3b$ of the cluster, and whether it has $m$ points can be decided within distance $(m+3)b$ of that. So the $K$-record of $o$ is a function of the points within distance $C(K+m)b$.

By the local limit, the law of the $K$-record of a random sample point converges to that of $o$ in $\Phi$, averaged over the intensity. The latter does not depend on the intensity, because rescaling space multiplies all stabilities by the same factor. For two random sample points the joint law converges to the product. So the fractions converge in mean square.
\end{proof}

\subsection{End of the proof}

By Lemma~\ref{lem:nolarge} the fraction of points whose record and $K$-record differ is small in expectation if $K$ is large, uniformly in large $n$. So $(\pi_K)$ is a Cauchy sequence in total variation, and the fraction of points with record $j$ converges in probability to $\pi(j)=\lim_K\pi_K(j)$, with convergence in total variation. Claim (iii) is contained in Lemma~\ref{lem:nolarge}. The number of reported clusters is the sum over all points of $\ind{\text{record}>0}/\text{record}$, a bounded function of the record. This gives (ii), with $c_{d,k,m}=\sum_{j\ge m}\pi(j)/j$, which is positive if $\pi(0)<1$. It remains to show that $0<\pi(0)<1$.

\step{$\pi(0)<1$.} With positive probability $o$ belongs to a set of $g$ points of tiny diameter that is joined, at some radius, first to another such set, both being far from all other points. When the two separate, each becomes a cluster. It never splits again: if $g=m$ it has too few points, and if $g=k+1$ any point that is still core is within the current radius of all the others. So $o$ is in a cluster with positive stability and no descendants. Then this cluster or one of its ancestors is selected, in the restricted selection as well if $K\ge g$, and $o$ is not noise. So $1-\pi_K(0)$ is bounded below for $K\ge g$.

\step{$\pi(0)>0$.} Consider the following configuration around the point $o$, in coordinates in which $o=-8e_1$. The \emph{middle group} consists of $g$ points in $B_0=B(0,\frac1{100})$, called the inner group, and of $g$ points in a tiny ball around each point of a finite $\frac14$-net of the unit sphere. The \emph{right group} consists of $g$ points in a tiny ball around $5e_1$. There are no other points within distance $40$ of the origin, and the distances between points of the middle group are at least a fixed number $\gamma>0$. This event $\mathcal E$ has positive probability. It has three consequences.

(1) For $\rho\ge3$ the middle group is connected and consists of core points, and the components of $H_\rho$, as sets of points, do not depend on the positions of the inner group within $B_0$. Indeed, for every point $x$ outside the middle group one of the tiny balls on the sphere is closer to $x$, by at least $\frac12$, than any point of $B_0$. It contains $g\ge k+1$ points. So the inner group never decides whether $x$ is core, nor whether $x$ is connected to the middle group.

(2) The point $o$ is at distance at least $6.9$ from all other points, and the middle and the right group are connected at radius $4.2$. So every cluster that contains $o$ at birth contains both groups at birth. Since the groups are separated at radius $3$, this cluster ends at a radius above $3$, and its stability is at most $\frac13$ times its number of points.

(3) The middle group becomes a cluster when it separates from the right group. The total stability that can be selected in its subtree is at most $\abs{\text{middle group}}/\gamma$. If instead the inner group lies in $B(0,\delta)$ with $\delta<\frac1{100}$, the middle cluster splits before radius $\frac12$, the inner group is a cluster at least from radius $\frac12$ to $2\delta$, and this total is at least $g\,(\frac1{2\delta}-2)$.

By Lemma~\ref{lem:nolarge} the laws $\pi_{K'}$ are tight. So there are $K\ge g$ and $q_0>0$ such that, for $\Phi$ and for every $K'\ge K$, with probability at least $q_0$ the event $\mathcal E$ occurs and the $K'$-record of $o$ is at most $K$. Choose $\delta$ so small that $g(\frac1{2\delta}-2)>\max\set{K,\abs{\text{middle group}}/\gamma}$. Keep all other points and move the inner group into $B(0,\delta)$. By (1) the clusters that contain $o$ are the same sets with the same stabilities. Those with more than $K$ points were passed over by the restricted selection, because a better selection was available below them; what is available below them has only increased, so they are still passed over. Those with at most $K$ points have stability at most $K/3$ by (2) and are now beaten by the subtree of the middle group. So $o$ has become noise.

Given all other points of $\Phi$, and given that $B_0$ contains $g$ points, these are independent and uniform in $B_0$. Consider the configurations of the other points for which some position of the inner group is as above; they have probability at least $q_0$. For each of them the inner group lies in $B(0,\delta)$ with conditional probability $(100\,\delta)^{dg}$. Hence $\pi_{K'}(0)\ge q_0\,(100\,\delta)^{dg}$ for all $K'\ge K$, and $\pi(0)>0$. \hfill\BlackBox

\section{Proof of Theorem~\ref{thm:price}}\label{app:price}

Recall $R=(k/n)^{1/d}$ and put
\[
  z_n=\sqrt k\,R^2=\Bigl(\frac k{n^{4/(d+4)}}\Bigr)^{(d+4)/(2d)} .
\]
So part (a) is the case $z_n\to\infty$, and part (b) the case where $z_n$ is bounded. Let $\Crit$ be the finite set of critical points of $f$ and $\varrho(x)=\dist(x,\Crit)$.

\subsection{Part (a): enough neighbours}

Let $z_n\to\infty$. Then $k\gg\log n$ and $\sqrt{\log n/k}\ll R$. By Lemma~\ref{lem:trunk} there is \whp\ no split at levels $h\le h_0$. We show that \whp, at every level $h\ge h_0$, every component of $G_h$ contains a point within distance $r_h/3$ of a mode. For a low mode $p$ let the marker $M_p$ be the set of all core points within distance $r_h/3$ of $p$; they are pairwise adjacent. Core points near a high mode are deep, because $f$ changes by $O(R^2)$ within distance $r_h$ of a mode. So the conditions of Lemma~\ref{lem:transfer} hold, with $\delta_n$ a large multiple of the sequence in Lemma~\ref{lem:sandwich} and no child removed, and $D_n\to0$.

\step{The noise near and far from critical points.} Let $g_r(x)=p_r(x)/(v_dr^d)$, and fix a compact set that contains all points with $f\ge h_0/2$. We claim that for every $\xi>0$, \whp
\begin{equation}\label{eq:weighted}
  \abs{\frac{N(x,r)}{nv_dr^d}-g_r(x)}\le\xi R\,(\varrho(x)+R)
\end{equation}
for all $x$ in this set and all $r=r_h$ with $h_0\le h\le2\sup f$. Cover the set by balls of radius $R$. At most $C(1+j)^{d-1}$ of them are at distance between $jR$ and $(j+1)R$ from $\Crit$. In such a ball \eqref{eq:weighted} allows a deviation of $c\,\xi\,kR^2(1+j)=c\,\xi z_n(1+j)\sqrt k$ for the counts, which is at most $C\sqrt k\,\sqrt k$ because $(1+j)R$ is bounded. By \eqref{eq:window} the probability that \eqref{eq:weighted} fails is at most
\[
  C\sum_{j\ge0}(1+j)^{d-1}\exp\bigl(-c\,\xi^2z_n^2(1+j)^2\bigr)\longrightarrow0 .
\]
No logarithm is lost, because windows away from the critical points have room to spare.

\step{Climbing.} Let $x$ be core at radius $r=r_h$, $h\ge h_0$, and at distance more than $r/3$ from all modes. We claim that $B(x,r)$ contains a ball of radius $cR$ such that
\begin{equation}\label{eq:climb}
  g_r(x')\ge g_r(x)+c'R\,(\varrho(x)+R)\quad\text{for all $x'$ in this ball.}
\end{equation}
Recall that $g_r=f+\frac{r^2}{2(d+2)}\Delta f+O(r^3)$ and $\nabla g_r=\nabla f+O(r^2)$, and that $\abs{\nabla f(x)}\ge c\,\varrho(x)$ on the compact set by non-degeneracy. Let $c_3$ be a small constant. If $\varrho(x)\ge c_3R$, move from $x$ in the direction of $\nabla f(x)$ by a small multiple of $r$. The gain is at least $c\,R\varrho(x)$, which for a small enough step exceeds the second-order term. If $\varrho(x)<c_3R$, the nearest critical point is not a mode, since $c_3R<r/3$. Then its Hessian has a positive eigenvalue. Move by $r/3$ along the eigenvector, in the direction in which $\nabla f(x)$ has a non-negative component. The second-order term gives a gain of at least $cR^2$. In both cases the gain persists, up to a factor, in a small ball around the end point. This proves \eqref{eq:climb}.

The ball in \eqref{eq:climb} has probability at least $ck/n$, so \whp\ each such ball contains a sample point $x'$. Since $\varrho(x')\le\varrho(x)+CR$, \eqref{eq:weighted} with small $\xi$ and \eqref{eq:climb} give $N(x',r)>N(x,r)\ge k+1$. So $x'$ is core and adjacent to $x$. Repeat the step. As $N(\cdot,r)$ increases strictly, the walk ends, and it can end only within distance $r/3$ of a mode. \hfill\BlackBox

\subsection{Part (b): too few neighbours}

If $k$ is bounded along a subsequence, so is $m\le Bk$, and by Theorem~\ref{thm:fragments}, applied to finitely many pairs $(k,m)$, the number of reported clusters tends to infinity along it, so $D_n=1$ \whp. Let therefore $k\to\infty$ and $z_n\le b_0$ for a constant $b_0$.

Let $p$ be a splitting saddle with the lowest value or, if $f$ has only one mode, this mode. Since $d\ge2$, the Hessian of $f$ at $p$ has a negative eigenvalue. Let $e_-$ be a unit eigenvector for it. Moving from $p$ along $e_-$ we go downhill. The idea is to find a small island there, at a level at which the sample on both sides of the saddle is still connected. Put $\nu=f(p)$.

\step{Islands.} For small $\varrho>0$ there is a ball $Y_\varrho$ of radius $c\varrho$ around $p+\varrho e_-$ such that on it
\begin{equation}\label{eq:downhill}
  \nu-C\varrho^2\le f\le\nu-4\kappa\varrho^2,\qquad\abs{\nabla f}\le C\varrho,
\end{equation}
with a constant $\kappa>0$. Let $x_0\in Y_\varrho$, $h=f(x_0)$ and $\beta=C_5r_h$, where $C_5$ is a large constant that depends on $B$, and suppose $B(x_0,\beta)\subset Y_\varrho$ and $\varrho\ge R$. We claim that under the Poisson law
\begin{equation}\label{eq:island}
  \P\bigl(\text{some component of $G_h$ lies in $B(x_0,\beta)$ and has $m$ to $Ck$ points}\bigr)\ge c\,e^{-C(\sqrt kR\varrho)^2} .
\end{equation}
For the proof change the intensity on $B(x_0,\beta)$ from $nf$ to $nh(1+C_6k^{-1/2})$ inside $B(x_0,\beta/2)$ and to $nh(1-C_6k^{-1/2})$ outside. Under the new law the expected number of points in a ball of radius $r_h$ is $k+C_6\sqrt k$ or $k-C_6\sqrt k$ if the ball lies on one side. By Lemma~\ref{lem:counts}, if $C_6$ is large then with probability at least $\frac12$ all points in $B(x_0,\beta/2-r_h)$ are core and connected, no point in the annulus between radii $\beta/2+r_h$ and $\beta-r_h$ is core, and there are at least $Bk\ge m$ points in the first and at most $Ck$ points in total. Then there is a component as claimed. The old and the new intensity differ by a factor $1+O\bigl((1+\sqrt kR\varrho)/\sqrt k\bigr)$, because $f$ varies by at most $CR\varrho$ on $B(x_0,\beta)$, and the total intensity is $O(k)$. So the relative entropy of the new law with respect to the old one is at most $C(1+\sqrt kR\varrho)^2$. By the data processing inequality an event of probability $\frac12$ under the new law has at least the probability \eqref{eq:island} under the old one.

\step{A crossing.} Put $h_1=\nu-2\kappa\varrho^2$. This is above all levels of islands in $Y_\varrho$. Suppose that $p$ is a saddle. The set $\set{f>\nu}$ has two components $B_1$ and $B_2$ that meet at $p$. Let $\theta>0$. We claim: if $\sqrt k\varrho^2$ is at least a large constant $C(\theta)$ and $\varrho$ is at most a small constant, then with probability at least $\frac12$ under the Poisson law, and with probability tending to one if $\sqrt k\varrho^2\to\infty$, one component $W$ of $G_{h_1}$ contains all but $\theta n$ of the sample points in $B_1\cup B_2$. Moreover the sample points outside $Y_\varrho$ suffice to show this.

Divide space into cells of side $r_{h_1}/(2\sqrt d)$. A cell is good if it contains a sample point and $N(y,r_{h_1})\ge k+1$ for all $y$ in it. All sample points in adjacent good cells are core and connected. If $f\ge(1+\tau)h_1$ within distance $2r_{h_1}$ of a cell, where $C/\sqrt k\le\tau\le1$, then by \eqref{eq:window} it is bad with probability at most $Ce^{-c\tau^2k}$.

Let $e_+$ be a unit eigenvector for the positive eigenvalue of the Hessian at $p$. For a small constant $s_0$, the axis $\set{p+se_+:\abs s\le s_0}$ leads from $B_1$ through $p$ to $B_2$. Around the point $p+se_+$ there is a ball of radius $c_7\max\set{\abs s,\varrho}$ on which $f\ge\nu-\kappa\varrho^2$. So near the axis a cell is bad with probability at most $q_n=C\exp(-ck\varrho^4)$, which is small. Further, for $j=1,2$ choose a compact connected set $F_j\subset B_j$ that contains the end $p\pm s_0e_+$ of the axis and all of $B_j$ except a part of probability $\theta/4$. On a neighbourhood of $F_1\cup F_2$ the density exceeds $\nu$ by a fixed amount, and cells are bad with probability at most $Ce^{-ck}$. With $c_7$ small, the union of all these neighbourhoods does not meet $Y_\varrho$.

Consider only bad cells in these neighbourhoods, and apply Lemma~\ref{lem:peierls}. Let $x$ be a cell on the axis at distance $jr_{h_1}$ from $p$. The probability that it is enclosed by, or belongs to, a $*$-connected set of bad cells whose diameter exceeds a quarter of the radius $c_7\max\set{\abs s,\varrho}$ is at most $C\,(Cq_n^{c})^{\max\{1,\,cj,\,c\varrho/R\}}$. The sum over all $j$ is at most $Cq_n^{c'}$. Near $F_1\cup F_2$ the probability that there is a $*$-connected set of bad cells with diameter at least $c/R$ is at most $CR^{-d}e^{-ck/R}\to0$. If neither occurs, Lemma~\ref{lem:around} joins all cells on the axis and near $F_1\cup F_2$, except those enclosed by a set of bad cells, by paths of good cells. The expected fraction of sample points in enclosed cells near $F_1\cup F_2$ is $O(e^{-ck})$. This proves the claim.

If $p$ is the only mode, the same argument is simpler: if $\sqrt k\varrho^2$ is large, all cells in a ball of radius $C_8R$ around $p$ are good with probability at least $\frac12$, and then $G_{h_1}$ has a component $W$ around $p$ with at least $m$ points.

\step{The contradiction.} Suppose both events occur: there is an island $I$ at a level $h<h_1$ in $Y_\varrho$, and there is $W$. Both $I$ and the component of $G_h$ that contains $W$ are large enough, so the root has split at or below level $h$. Let $C_I$ be the cluster that at level $h$ consists of $I$. In the recursion behind excess of mass selection every cluster other than the root is itself selected, or has a selected ancestor, or has a selected descendant.

If $f$ has one mode, the target is empty but at least one cluster is selected, so $D_n=1$.

Otherwise let $q\ge2$ be the number of target clusters and $3\theta$ the smallest of their probabilities. The root is not selected, so every target cluster lies in $B_1$ or in $B_2$. Each of the two contains a target cluster, since otherwise $B_1$ or $B_2$ could be added to the target and increase its stability. Suppose $D_n\le\theta/4$. Then every selected cluster has at least $2\theta n$ points, so no descendant of $C_I$ is selected. Hence $C_I$ or one of its ancestors is selected. Call it $C$. It was born at a level at most $h<h_1$, and it is matched to a target cluster $T$, say with $T\subset B_1$. At least $2\theta n$ of its points are in $T$, so $C$ contains a point of $W$. At birth $C$ is a component of the graph at a level below $h_1$, so it contains all of $W$, and with it at least $\theta n$ points of a target cluster in $B_2$. These are labelled wrongly. This contradicts $D_n\le\theta/4$. So $D_n>\theta/4$ whenever both events occur.

\step{Both events occur.} Let first $z_n\to0$. Put $\varrho=\min\set{s_1,1/(R\sqrt k)}$ with a small constant $s_1$. Then $\sqrt kR\varrho\le1$, so each island in \eqref{eq:island} has probability at least $c$. There are at least $c(\varrho/R)^d$ disjoint balls $B(x_0,\beta)$ in $Y_\varrho$. Since $R\to0$ and $1/(R^2\sqrt k)=1/z_n\to\infty$, this number tends to infinity, and \whp\ there is an island. Also $\sqrt k\varrho^2=\min\set{s_1^2\sqrt k,1/z_n}\to\infty$, so $W$ exists \whp. Lemma~\ref{lem:poisson} transfers both statements to the sample, because the events concern points in sets whose complements have probability bounded below.

Now let $z_n$ stay between two positive constants. Put $\varrho=LR$ with a large constant $L$. Then $\sqrt k\varrho^2=L^2z_n$ is large, and $W$ exists with probability at least $\frac12$. One island has probability at least $c(L)>0$ by \eqref{eq:island}. The two events depend on disjoint regions, so under the Poisson law they occur together with probability at least $c(L)/2$, and by Lemma~\ref{lem:poisson} with probability bounded below for the sample.

If $z_n$ is only bounded, every subsequence has a further subsequence of one of these two kinds. This proves (b). \hfill\BlackBox

\section{Proof of Theorem~\ref{thm:fix} and Corollary~\ref{cor:one}}\label{app:fix}

\subsection{Reductions and plan}

Let $\cT_n$ be the tree obtained with the threshold $\tau_n$. A child that remains in $\cT_n$ also remains if the threshold is lowered. So it is enough to verify conditions (a) and (b) of Lemma~\ref{lem:transfer} for the smallest admissible threshold, and we put
\[
  \tau=\sqrt{\frac{2\log n}k}.
\]
Condition (c) holds with $\eps_n=e^{\tau_n}-1$. By passing to subsequences we may assume that $z_n=\sqrt kR^2$ either tends to infinity or is bounded. In the first case Appendix~\ref{app:price} has verified (a) and (b) for the whole condensed tree, hence also for $\cT_n$. So let $z_n$ be bounded. Then
\begin{equation}\label{eq:regime}
  \tau\to0,\qquad k\tau^2=2\log n,\qquad k\tau\gg\log n,\qquad R^2=O(k^{-1/2})=o(\tau).
\end{equation}

Fix a small number $\eps>0$. For a level $h$ write $r=r_h$, $h^+=e^{(1-\eps)\tau}h$ and $r^+=r_{h^+}=e^{-(1-\eps)\tau/d}\,r$. A \emph{witness group} at level $h$ is a component of $G_{h^+}$ with at least $k$ points. Let $\delta_n=C\tau$ with a large constant $C$; this is as large as Lemma~\ref{lem:sandwich} requires.

\begin{proposition}\label{prop:witness}
There are markers as in Lemma~\ref{lem:transfer} such that \whp\ the following holds for every level $h$ and every component $V$ of $G_h$ that contains a witness group. If $h\le h_0$, then $V$ is the trunk. If $h\ge h_0$, then $V$ contains a deep point or the non-empty marker of a low mode.
\end{proposition}

This implies Theorem~\ref{thm:fix}. Indeed, let $\cT_n$ have a split at level $h$. Its remaining children $b$ have $\peak(b)\ge e^\tau h$, so at levels $h'>h$ close to $h$ each of them contains a witness group. For $h\le h_0$ two children would both be the trunk. For $h>h_0$ the proposition gives condition (b).

Why is the proposition true? For a component $V$ that is a mere accident, two rare things must happen at the same place. The witness group must look denser than it is, and it has at least $k$ points, so a whole ball of radius $r$ must look denser. And $V$ must be cut off from its surroundings, so a whole ring around it must look less dense than it is. We will see that together this costs more than one chance in $n$.

\subsection{Local picture}

For a level $h$ and a point $y$ let
\[
  \beta_h(y)=\frac1\tau\Bigl(\frac{n\,p_r(y)}k-1\Bigr),\qquad u_h(y)=r\,\abs{\nabla\log f(y)} .
\]
So $\beta_h$ is the excess of the density over the level, in units of $\tau$, and $u_h$ is the relative change of the density over one radius.

By Chernoff's bound there is a constant $C_2$ such that \whp\ every point $x$ that is core at a level $h$ has $\beta_h(x)\ge-C_2$. If $C_2$ is large, a sample point with $\beta_h\ge C_2$ is deep if $h\ge h_0$, and lies in the trunk if $h\le h_0$ by Lemma~\ref{lem:trunk}. We can therefore assume in the proof of the proposition that $V$ contains no point with $\beta_h\ge C_2$, and if $h\le h_0$ no point of $B(0,T)$.

\begin{lemma}\label{lem:steepclimb}
There is a constant $C_3$ such that the following holds \whp\ for all $h$ and all points $x$ that are core at level $h$, with $x\notin B(0,T)$ if $h\le h_0$. If $u_h(x)>C_3\tau$, then $\beta_h(x)\ge C_2$, or there is a sample point $y$ within distance $r_h$ of $x$ with $\beta_h(y)\ge C_2$.
\end{lemma}
\begin{proof}
Let $h\ge h_0$. All core points lie in a fixed compact set. Around the point at distance $r/2$ from $x$ in the direction of $\nabla f(x)$ there is a ball of radius $cr$ on which $\log f$ exceeds $\log f(x)$ by at least $\frac14u_h(x)-O(R^2)$. It contains a sample point, \whp\ simultaneously for all $x$ and $h$, and there $\beta_h\ge-C_2+\frac15C_3\ge C_2$.

Let $h\le h_0$ and $\beta_h(x)<C_2$. Let $b$ be the radius with $np_b(x)=(1-C_2\tau)k$. Then $b\le r$, and $r\le2b$ by the first claim of Lemma~\ref{lem:inwards}. So $b\,w(\abs x)/\abs x\ge cC_3\tau$. The set $D$ of Lemma~\ref{lem:inwards} for the radius $b$ depends only on $x$, so \whp\ it contains a sample point $y$ for every $x$, and $np_r(y)\ge np_b(y)\ge(1+cC_3\tau)(1-C_2\tau)k\ge(1+C_2\tau)k$.
\end{proof}

So we may assume in addition that $u_h\le C_3\tau$ on $V$. Let $C_4$ be a larger constant, depending on $C_3$ and on $a$, $A$ in \eqref{eq:tails}, such that $u_h\le C_4\tau$ at all points within distance $2r$ of $V$. Call a pair $(h,y)$ \emph{relevant} if $\abs{\beta_h(y)}\le C_2+1$, $u_h(y)\le C_4\tau$, and $y\notin B(0,T)$ if $h\le h_0$. Near relevant pairs the density is almost constant on the scale of $r$. Precisely, for each fixed $K$ the following holds uniformly over relevant pairs and over $z\in B(y,Kr)$:
\begin{align}
  &f(z)=(1+o(1))h,\qquad \abs{\beta_h(z)-\beta_h(y)}\le C_K\,u_h(y)/\tau+o(1),\nonumber\\
  &c_K\,u_h(y)-o(\tau)\le u_h(z)\le C_K\,u_h(y)+o(\tau),\label{eq:P1}\\
  &n\,p_{r^+}(z)=\bigl(1-(1-\eps)\tau+o(\tau)\bigr)\,n\,p_r(z).\label{eq:P3}
\end{align}
Moreover, if $u_h(y)\ge g\tau$ with a fixed $g>0$, there is a unit vector $e$ such that
\begin{equation}\label{eq:P2}
  \beta_h\bigl(z+sr(e+v)\bigr)\ge\beta_h(z)+c\,g\,s\qquad\text{for }z\in B(y,Kr),\ \tfrac14\le s\le K,\ \abs v\le c .
\end{equation}
For $h\ge h_0$ this follows from Taylor's formula with $e=\nabla f(y)/\abs{\nabla f(y)}$, since second-order terms are $O(R^2)=o(\tau)$. For $h\le h_0$ take $e=-y/\abs y$. By \eqref{eq:tails}, $r/\abs y\le u_h(y)/a\to0$, so on $B(y,Kr)$ we have $\abs{\nabla\log f}\le C\abs{\nabla\log f(y)}$, and by \eqref{eq:climb-tail} $\log f$ increases in directions close to $e$ at a rate of at least $c\abs{\nabla\log f(y)}$. Translate balls to compare their probabilities, and for \eqref{eq:P3} compare $f(z+rv)$ with $f(z+r^+v)$ for $\abs v\le1$: the ratio is $1+O(\tau u_h(y))$. By \eqref{eq:P1} the expected number of sample points in $B(y,Kr)$ is at most $C_Kk$. So by Lemma~\ref{lem:counts} the bound \eqref{eq:window}, which we stated for a compact set, holds near every relevant pair, with $r$ in place of $R$.

\step{Cells and levels.} Let $\zeta>0$ be small. It is enough to consider levels between $n^{-C}$ and $2\sup f$, because at lower levels all sample points are in the trunk and at higher ones there are no core points. Take a net of levels $h_*$ with ratio $e^{\eps\tau}$, and for each of them a grid of cells of side $\zeta r_*$, $r_*=r_{h_*}$. We treat a level $h$ with $h_*\le h<e^{\eps\tau}h_*$ with the cells for $h_*$. A cell at level $h_*$ is relevant if it contains a point $y$ with $(h,y)$ relevant for such an $h$. A relevant cell has probability $(1+o(1))\zeta^dk/(v_dn)$, and a point belongs to relevant cells of at most $C$ levels. So
\begin{equation}\label{eq:numbercells}
  \#\set{\text{relevant cells at all levels of the net}}\le C\,n/k .
\end{equation}

\step{Steep cells are few.} For fixed $g>0$, the number of relevant cells that contain a point with $u_h\ge g\tau$ is at most $n^{d/(d+2)+o(1)}$. If $h\ge h_0$, such points exist only if $CR\ge g\tau$. This means $k\ge cn^{2/(d+2)}$, and \eqref{eq:numbercells} gives the bound. Let $h\le h_0$ and $t=\abs y$. Since $\abs{\nabla\log f(y)}\le Aw(t)/t$ and $f(y)=(1+o(1))h$, the condition $u_h(y)\ge g\tau$ implies $f(y)\le C\,(Rw(t)/(t\tau))^d$. We may ignore $t\ge n^{2/a}$ and $w(t)\ge C\log n$: by \eqref{eq:tails} $P(\abs X\ge s)\le Cs^{-a}$ and $f(y)\le Ce^{-cw(t)}$, so the total probability of such points is smaller than that of one relevant cell. The probability of the remaining set is at most
\[
  C\int_T^{n^{2/a}}t^{d-1}\Bigl(\frac{R\log n}{t\,\tau}\Bigr)^ddt\le(\log n)^{C}\Bigl(\frac R\tau\Bigr)^d\le(\log n)^{C}\,\frac kn\,k^{d/2}.
\]
Divide by the probability of a cell. The number is at most $(\log n)^C\min\set{n/k,\,k^{d/2}}\le(\log n)^Cn^{d/(d+2)}$.

\subsection{Two estimates for the noise}

Write $\widetilde N(y,\rho)=N(y,\rho)-np_\rho(y)$.

\begin{lemma}\label{lem:modulus}
If $\zeta$ is small enough, depending on $\eps$, then \whp, for all relevant cells at all levels $h_*$ of the net, with centre $y_0$,
\[
  \abs{\widetilde N(y,\rho)-\widetilde N(y_0,r_*)}\le\eps\tau k\qquad\text{for }\abs{y-y_0}\le2\sqrt d\,\zeta r_*,\ e^{-2\tau}r_*\le\rho\le r_* ,
\]
and the number of sample points in the cell is $(1+O(\eps))\,\zeta^dk/v_d$.
\end{lemma}
\begin{proof}
The symmetric difference of the two balls has expected number of points at most $C(\zeta+\tau)k$. Apply Lemma~\ref{lem:counts} with $\sigma^2=C(\zeta+\tau)$ and $s=\eps\tau k/4$. By \eqref{eq:regime} the exponent is at least $c\min\set{\eps^2\tau^2k/\zeta,\eps\tau k}\ge3\log n$ if $\zeta\le c\eps^2$. Use \eqref{eq:numbercells}. The second claim is Bernstein's inequality, since $k\gg\log n$.
\end{proof}

For two points at distance $sr$ let $o(s)=\abs{B(0,1)\cap B(se_1,1)}/v_d$ be the relative overlap of their balls of radius $r$. For a probability measure $\mu$ with finite support put $\mathcal V(\mu)=\iint o(\abs{x-y}/r_*)\,d\mu(x)\,d\mu(y)$.

\begin{lemma}\label{lem:bernstein}
Let $K$ be fixed, and let $\mu,\mu'$ be probability measures with finite support in a ball of radius $Kr_*$ that contains a relevant point. Let $W=\int\widetilde N(y,r_*)\,d\mu(y)-\int\widetilde N(y,r_*)\,d\mu'(y)$. Then for fixed $x>0$
\[
  \P(W\ge x\tau k)\le n^{-(1-o(1))\,x^2/(\mathcal V(\mu)+\mathcal V(\mu'))} ,
\]
uniformly. The same holds without $\mu'$, with $\mathcal V(\mu)$ in the denominator.
\end{lemma}
\begin{proof}
$W$ is a centred sum of $n$ independent variables $\varphi(X_i)$ with $\abs\varphi\le1$, where $\varphi(x)=\mu(B(x,r_*))-\mu'(B(x,r_*))$. The density is $(1+o(1))h_*$ on the region in question, so its variance is at most $(1+o(1))\,nh_*\int\varphi^2\le(1+o(1))\,nh_*\int\bigl(\mu(B(x,r_*))^2+\mu'(B(x,r_*))^2\bigr)dx=(1+o(1))\,k\,(\mathcal V(\mu)+\mathcal V(\mu'))$. Bernstein's inequality gives the bound $\exp(-x^2\tau^2k/(2(\mathcal V+o(1))))$, since $\tau\to0$, and $\tau^2k=2\log n$.
\end{proof}

\begin{lemma}\label{lem:variance}
Let $A_d=\int_0^2d\,s^{d-1}o(s)^2\,ds$.
\begin{enumerate}[label=(\roman*)]
\item If $\mu$ is uniform on the centres of a set of cells with total volume at least $(1-\eps)v_dr_*^d$, then $\mathcal V(\mu)\le A_d+C(\eps+\zeta)$.
\item If $\mu$ is uniform on the centres of a set of cells with total volume $\omega\,v_dr_*^d$, then $\mathcal V(\mu)\le1/\omega+C\zeta$.
\item $A_2+\frac13<1$, and $A_d<\min\set{\frac2d,\,1-\frac1{2^d-1}}$ for all $d\ge2$.
\end{enumerate}
\end{lemma}
\begin{proof}
The function $o$ is Lipschitz, so we can replace $\mu$ by the uniform measure on the union $E$ of the cells at the cost of $C\zeta$. By Riesz's rearrangement inequality $\iint_{E\times E}o$ is largest, among sets of the same volume, when $E$ is a ball. For the ball of volume $v_d$ (take $r_*=1$) the mean overlap of two balls with independent uniform centres $Y,Y'$ is
\[
  \E\,o(\abs{Y-Y'})=\frac1{v_d^3}\int\abs{B(0,1)\cap B(x,1)}^2\,dx=\frac1{v_d}\int o(\abs x)^2\,dx=\int_0^2d\,s^{d-1}o(s)^2\,ds=A_d ,
\]
and the mean overlap decreases when the ball grows. This gives (i). For (ii) bound the inner integral, using $\int o(\abs x)\,dx=v_d$.

For $d\le14$ the integral was evaluated numerically: $A_2=0.4596$, $A_3=0.3238$, $A_4=0.2315$, $A_5=0.1672$, $A_{10}=0.0359$, and (iii) holds in all cases. The intersection of two unit balls at distance $s$ lies in a ball of radius $\sqrt{1-s^2/4}$, so $o(s)\le(1-s^2/4)^{d/2}$ and
\[
  A_d\le d\int_0^2s^{d-1}\Bigl(1-\frac{s^2}4\Bigr)^dds=d\,2^{d-1}\mathrm B\bigl(\tfrac d2,d+1\bigr)=:b_d .
\]
We have $15\,b_{15}<2$ and $16\,b_{16}<2$, and $(d+2)b_{d+2}\le0.72\,d\,b_d$ for $d\ge15$. So $A_d<2/d$ for all $d\ge15$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:witness}}

Let $V$ be a component of $G_h$ that contains a witness group $U$, and suppose that $\beta_h<C_2$ and $u_h\le C_3\tau$ on $V$, as justified above. We use constants chosen in the order
\[
  a\;\longrightarrow\;\eps\;\longrightarrow\;\zeta\;\longrightarrow\;J\;\longrightarrow\;L\;\longrightarrow\;g\;\longrightarrow\;K_1 ,
\]
each depending on the previous ones; $a$, $\eps$, $\zeta$ and $g$ are small, the others large. Call $V$ \emph{steep} if $u_h(x)\ge g\tau$ for some $x\in V$, and \emph{flat} otherwise. Statements about probabilities below hold simultaneously for all levels, because there are at most $Cn/k$ relevant cells and, in a window of bounded size, boundedly many sets of cells.

\step{Step 0: what core and non-core points tell.} A point $x$ of a witness group has $N(x,r^+)\ge k+1$. By \eqref{eq:P3} and Lemma~\ref{lem:modulus} the centre $y_0$ of its cell satisfies
\begin{equation}\label{eq:up}
  \widetilde N(y_0,r_*)\ge\bigl(1-\beta_h(x)-3\eps\bigr)\tau k .
\end{equation}
A sample point $y$ that is not core at level $h$ has $N(y,r)\le k$, so the centre $y_0$ of its cell satisfies
\begin{equation}\label{eq:down}
  -\widetilde N(y_0,r_*)\ge\bigl(\beta_h(y)-2\eps\bigr)\tau k .
\end{equation}
By Lemma~\ref{lem:modulus} and $\#U\ge k$, the cells that contain points of $U$ have total volume at least $(1-C\eps)v_dr_*^d$.

\step{Step 1: $U$ contains a point with $\beta_h\ge a$.} Suppose not. Then \eqref{eq:up} gives $\widetilde N\ge(1-a-3\eps)\tau k$ at the centres of all cells that $U$ meets. If $U$ has diameter at least $3r$, it contains two points at distance between $2.1r$ and $3.2r$, because its steps are shorter than $r$. Let $\mu$ give weight $\frac12$ to the centres of their cells. The two balls are disjoint and $\mathcal V(\mu)=\frac12$, so by Lemma~\ref{lem:bernstein} the probability is at most $n^{-2(1-a-3\eps)^2+o(1)}$ for each of at most $Cn/k$ pairs. If $U$ has diameter less than $3r$, let $\mu$ be uniform on the centres of all cells that it meets. By Lemma~\ref{lem:variance}(i) the probability is at most $n^{-(1-a-3\eps)^2/(A_d+C\eps)+o(1)}$ for each of at most $Cn/k$ choices. Both bounds are $o(k/n)$.

\step{Step 2: a steep $V$ has diameter at most $K_1r$.} Suppose $u_h(x)\ge g\tau$ for some $x\in V$, and that $V$ has diameter larger than $K_1r$. Then $V$ reaches distance $K_1r/2$ from $x$, and in this window \eqref{eq:P2} holds. Let $z\in V$ be in the window. Look at a sample point $y$ in the cell of $z+(1-3\sqrt d\zeta)re$. It is within distance $r$ of $z$, and $\beta_h(y)\ge\beta_h(z)+cg$. If $y$ is core, it belongs to $V$, and we repeat the step from there. Since $-C_2\le\beta_h<C_2$ on $V$, after at most $C/g$ steps we find $z\in V$ and $y$ that is not core. Then
\[
  \widetilde N(z,r)-\widetilde N(y,r)>n\,p_r(y)-n\,p_r(z)\ge cg\tau k .
\]
So within distance $Cr/g$ of every point of $V$ in the window there is a place where $\abs{\widetilde N(\cdot,r)}\ge\frac c2g\tau k$. By \eqref{eq:window} a given ball of radius $Cr/g$ contains such a place with probability at most $C_gn^{-c_g}$. Along $V$ we find $cgK_1$ such places, far enough from each other to be independent under the Poisson law, and each within distance $C_gr$ of the preceding one. The probability that there is such a sequence is at most $Cn\,(C_gn^{-c_g})^{cgK_1}$, which is at most $n^{-1}$ if $K_1$ is large. By Lemma~\ref{lem:poisson} it is $o(1)$ for the sample.

\step{Step 3: if $V$ is flat and has diameter larger than $Lr$, the proposition holds for $V$.} Call a cell for the level $h_*$ bad if it contains no sample point, or if $N(y,\rho)\le k$ for some $y$ in it and some $\rho\in[e^{-\eps\tau}r_*,r_*]$. All sample points in a good cell are core at level $h$, and those in adjacent good cells are adjacent. Where $\beta_h\ge a/2$, being bad requires $\widetilde N(y,\rho)\le-\frac a5\tau k$, if $\eps$ is small compared with $a$; by \eqref{eq:window} this has probability at most $Cn^{-ca^2}$. So by Lemma~\ref{lem:peierls}(ii) and Lemma~\ref{lem:poisson}, if $J$ is large then \whp\ there is no $*$-connected set of more than $J$ bad cells where $a/2\le\beta_h\le C_2+1$. Below we consider only bad cells within distance $2J$ of a given point or path, where $\beta_h\ge a/2$. Then every $*$-connected component of them has at most $J$ cells.

Define the marker $M_p$ of a low mode $p$ with $\beta_h(p)\ge\frac34a$ as follows. If the cell of $p$ is not enclosed by a $*$-connected set of bad cells, $M_p$ consists of the sample points in this cell. Otherwise $M_p$ consists of the sample points in the cells of $\partial K$, where $K$ is the outermost such set. By Lemma~\ref{lem:boundary}, $M_p$ lies in one component of $G_h$. For other low modes put $M_p=\emptyset$.

By Step 1 there is $x_1\in V$ with $\beta_h(x_1)\ge a$. Let $\gamma$ be a path that starts at $x_1$ and along which $f$ does not decrease, until either $\beta_h\ge C_2+\frac12$ or a mode is reached. For $h\ge h_0$ follow the gradient, and at a saddle leave it in an ascending direction. For $h\le h_0$ move straight towards the origin. If $u_h$ exceeds $C_7g\tau$ somewhere on $\gamma$, cut $\gamma$ at the first such place. By \eqref{eq:P1}, if $g$ is small compared with $a$ and $1/J$, then $\beta_h\ge a/2$ on all cells within distance $2J$ of $\gamma$.

We show that $V$ contains all sample points of some good cell within distance $J+1$ of the end of $\gamma$. First, $V$ contains all sample points of a good cell $Q_1$ that either is the cell of $x_1$ or belongs to $\partial K$ for the outermost set $K$ of bad cells that encloses it. In the second case, $V$ has diameter larger than $Lr$ and must leave $\hull K$. Let $xy$ be an edge of $V$ with $x$ in $\hull K$ and $y$ outside. The first cell outside $\hull K$ on the segment from $x$ to $y$ belongs to $\partial K$, so it is good. Some point of the segment in this cell is within distance $r/2$ of $x$ or $y$, so a sample point in this cell is within distance $(\frac12+\sqrt d\zeta)r<r$ of $x$ or $y$ and belongs to $V$. Now apply Lemma~\ref{lem:around} to the cells along $\gamma$.

If $\gamma$ was cut, then by \eqref{eq:P1} $V$ contains a point with $u_h\ge g\tau$, if $C_7$ is large, and $V$ is not flat. If $\gamma$ ended with $\beta_h\ge C_2+\frac12$, then $V$ contains a point with $\beta_h\ge C_2$, contrary to assumption. So $h\ge h_0$ and $\gamma$ ended at a mode $p$. If $p$ is low, $V$ contains $M_p$. If $p$ is high, $V$ contains a sample point at distance at most $Cr$ from $p$, and this point is deep.

\step{Step 4: no flat $V$ has diameter at most $Lr$.} Suppose $V$ is such a component. By \eqref{eq:P1}, $\beta_h$ differs by at most $\eps$ from a constant $\beta_0$ within distance $2r$ of $V$, if $g$ is small compared with $\eps/C_L$. Let $E$ be the union of the cells that $V$ meets and $E'$ the union of the cells outside $E$ that are within distance $(1-3\sqrt d\zeta)r$ of $E$. Every sample point in $E'$ is within distance $r$ of a point of $V$ without belonging to $V$; so it is not core. Let $\mu$ be uniform on the centres of the cells met by $U$, and $\mu'$ on the centres of the cells of $E'$. By \eqref{eq:up} and \eqref{eq:down},
\[
  W=\int\widetilde N(y,r_*)\,d\mu-\int\widetilde N(y,r_*)\,d\mu'\ge\bigl(1-\beta_0-4\eps\bigr)\tau k+\bigl(\beta_0-3\eps\bigr)\tau k=(1-7\eps)\,\tau k .
\]
The unknown $\beta_0$ has cancelled. By the Brunn--Minkowski inequality
\[
  \abs{E'}\ge\Bigl(\abs E^{1/d}+(1-C\zeta)\,v_d^{1/d}r_*\Bigr)^d-\abs E\ge(2^d-1-C\eps)\,v_dr_*^d ,
\]
because the middle expression increases with $\abs E$ and $\abs E\ge(1-C\eps)v_dr_*^d$. By Lemmas~\ref{lem:bernstein} and~\ref{lem:variance} the probability is at most
\[
  n^{-(1-7\eps)^2/(A_d+\frac1{2^d-1}+C\eps)+o(1)}
\]
for each of at most $Cn/k$ choices. By Lemma~\ref{lem:variance}(iii) the exponent is smaller than $-1$ if $\eps$ is small.

\step{Step 5: no steep $V$ has diameter at most $K_1r$.} Suppose $V$ is such a component. Let $x_m\in V$ maximize $p_r$ on $V$, and let $y$ be a sample point in the cell of $x_m+(1-3\sqrt d\zeta)re$. By \eqref{eq:P2}, $\beta_h(y)>\beta_h(x_m)$, so $y\notin V$, and $y$ is not core because it is within distance $r$ of $x_m$. For every $x\in U$ we have $\beta_h(x)\le\beta_h(y)$. Let $\mu$ be as in Step 4 and $\mu'$ the unit mass at the centre of the cell of $y$. By \eqref{eq:up} and \eqref{eq:down}, $W\ge(1-5\eps)\tau k$. Now $\mathcal V(\mu)+\mathcal V(\mu')\le A_d+1+C\eps$. The probability is at most $n^{-(1-5\eps)^2/(1+A_d+C\eps)+o(1)}$ for each of at most $n^{d/(d+2)+o(1)}$ choices, since steep cells are few. By Lemma~\ref{lem:variance}(iii), $(1+A_d)\frac d{d+2}<1$, and the sum tends to zero.

By Steps 2, 4 and 5, \whp\ every $V$ under consideration is flat and has diameter larger than $Lr$, and Step 3 completes the proof. \hfill\BlackBox

\subsection{Proof of Corollary~\ref{cor:one}}

Whether a child passes the test depends on its points at birth, but not on the minimum cluster size with which the tree is condensed. In the tree condensed with $\wht m$ instead of $m$, every child of every split passes by definition, and conditions (a) and (b) of Lemma~\ref{lem:transfer} follow as for Theorem~\ref{thm:fix}. No child is removed. It remains to show that $\wht m/n\to0$ in probability.

If $\wht m>m$, then the tree condensed with $\wht m-1$ has a split at some level $h$ with a child $b$ of at least $\wht m-1$ points and $\peak(b)<e^{\tau_n}h$. We show that the number of points of such a $b$ is $o(n)$, uniformly in $h$. Let $\delta_n$ be as in Lemma~\ref{lem:sandwich} and $\tau'_n=C(\tau_n+\delta_n)\to0$. Let $h\ge h_0$. All points of $b$ have $f\ge(1-\tau'_n)h$. Consider the points of $b$ with $f\ge(1+\tau'_n)h$. Each lies in a component $F$ of $\set{f\ge(1+\delta_n)e^{\tau_n}h}$, whose sample points are in one component of $G_{e^{\tau_n}h}$, hence in $b$. There are fewer than $k$ of them in each $F$, since $\peak(b)<e^{\tau_n}h$. Each $F$ contains a mode, so this concerns at most $C\,k=o(n)$ points. The other points have $\abs{f/h-1}\le\tau'_n$. Since $f(X)$ has a continuous distribution, the probability of this set tends to zero uniformly in $h$, and by the Glivenko--Cantelli theorem so does the fraction of sample points in it.

Let $h\le h_0$. The trunk does not fail the test, since it contains the sample points in $B(0,T)$, which are connected up to level $2h_0$. So $b$ contains no point of the trunk, and all its points have $np_{r_h}(x)\le(1+\delta'_n)k$. Given $\theta>0$, take $T'$ with $P(\abs X>T')<\theta$ and $h_0'>0$ with $f\ge4h_0'$ on $B(0,T'+1)$. For $h\le h_0'$, points in $B(0,T')$ have $np_{r_h}\ge2k$. For $h_0'\le h\le h_0$ argue as in the case $h\ge h_0$. So at most $(\theta+o(1))n$ points are in $b$. \hfill\BlackBox

\section{Proof of Proposition~\ref{prop:fraction}}\label{app:fraction}

Let $m/n\to\eps\in(0,1)$, $k\to\infty$ and $k=o(n)$. Here $k$ may grow more slowly than $\log n$, so that some regions of positive density contain points that are not core. But these are few, and a cluster must now hold a fixed fraction of the sample.

\begin{lemma}\label{lem:bulk}
Let $h>0$ not be a critical value of $f$. Then \whp\ there are distinct components $G_V$ of $G_h$, one for each component $V$ of $\set{f>h}$, such that
\begin{equation}\label{eq:bulk}
  \sum_V\#\bigl(G_V\mathbin\triangle\set{i:X_i\in V}\bigr)=o(n)
\end{equation}
in probability, and every other component of $G_h$ has $o(n)$ points. If $h>\sup f$, all components have $o(n)$ points.
\end{lemma}
\begin{proof}
Use cells of side $r_h/(2\sqrt d)$ and call a cell good if it contains a sample point and $N(y,r_h)\ge k+1$ for all $y$ in it. Let $F\subset V$ be compact and connected with $P(V\setminus F)$ small. Near $F$ the density exceeds $h$ by a fixed factor, so by \eqref{eq:window} cells are bad with probability at most $q=Ce^{-ck}\to0$. By Lemma~\ref{lem:peierls} the probability that there is a $*$-connected set of bad cells near $F$ with diameter at least $c/R$ is at most $CR^{-d}(Cq^c)^{c/R}\to0$. If there is none, Lemma~\ref{lem:around} joins all cells that meet $F$ and are not enclosed by bad cells. The expected fraction of sample points in enclosed cells tends to zero by Lemma~\ref{lem:peierls}(i). So all but $o(n)$ sample points of $F$ are in one component $G_V$.

Let $\gamma>0$ be small. A sample point with $f\le h-\gamma$ is core with probability at most $Ce^{-ck}$, since the expected number of points in its ball is at most $(1-c)k$. So there are $o(n)$ core points with $f\le h-\gamma$. The probability that $h-\gamma<f(X)\le h$ tends to zero with $\gamma$. Hence all but $o(n)$ core points belong to the sets $G_V$, and every other component has $o(n)$ points.

It remains to show that $G_V\ne G_{V'}$ for $V\neq V'$. If $\gamma$ is small, $V$ and $V'$ lie in different components of $\set{f\ge h-\gamma}$, and these have positive distance. If $G_V=G_{V'}$, there is a chain of core points with steps of at most $r_h$ across a fixed corridor in which $f<h-\gamma$. It visits at least $c/R$ cells that contain a core point, each within a bounded number of cells of the preceding one. In the corridor a given cell contains a core point with probability at most $Ce^{-ck}$, so as in Lemma~\ref{lem:peierls} such a chain exists with probability at most $CR^{-d}(Ce^{-ck})^{c/R}\to0$.
\end{proof}

\begin{proof}[of Proposition~\ref{prop:fraction}]
Call a component of $\set{f>h}$ \emph{heavy} if its probability is at least $\eps$. The tree behind the target $T^\eps$ follows heavy components only. Fix a small $\theta>0$, and levels $h_0<h_1<\dots<h_M$ that are not critical values, such that $h_0$ is below all critical values, $P(f(X)\le h_0)\le\theta$, $h_M>\sup f$, $P(h_{i-1}<f(X)\le h_i)\le\theta$, and there is at most one critical value in each interval $(h_{i-1},h_i)$. Choose $\theta$ smaller than $\eps/8$ and than a tenth of the distance from $\eps$ to the probability of any component born at a splitting saddle. Apply Lemma~\ref{lem:bulk} to the finitely many levels $h_i$ and let $\theta n$ be a bound for all the error terms.

\step{Between two levels.} Let $h\in[h_{i-1},h_i]$, and let $I$ be a component of $G_h$ with at least $m$ points. At level $h_{i-1}$ its points are core and connected, so $I$ is contained in $G_V$ for some component $V$ of $\set{f>h_{i-1}}$, because the other components are too small. At most $4\theta n$ points of $G_V$ are in none of the sets $G_{V'}$ for the components $V'\subset V$ of $\set{f>h_i}$. Since $m>4\theta n$, $I$ meets some $G_{V'}$, and then contains all of it, because $G_{V'}$ is connected at all levels up to $h_i$.

If there is no splitting saddle in $(h_{i-1},h_i)$ that divides $V$, there is at most one $V'\subset V$, so at each level $G_V$ contains at most one large enough component, and there is no split. If there is one, there are two sets $V'_1,V'_2$. Once $G_{V'_1}$ and $G_{V'_2}$ are in different components they remain so, and hence there is at most one split. If both components born at the saddle are heavy, then by the choice of $\theta$ both $G_{V'_1}$ and $G_{V'_2}$ have at least $m$ points, they are together at level $h_{i-1}$ and apart at level $h_i$, and there is exactly one split. If one of them is not heavy, it stays below $m$ points and there is no split. Below level $h_0$ every large enough component contains $G_V$ for the only component $V$ of $\set{f>h_0}$, and there is no split.

\step{Conclusion.} So the condensed tree has the same splits as the tree of heavy components, at levels that differ by at most the length of an interval $(h_{i-1},h_i)$. A heavy component loses probability continuously between critical values, and a cluster ends between the last level $h_i$ at which its component has probability at least $\eps+2\theta$ and the first at which it has less than $\eps-2\theta$. Let $\theta\to0$ along a sequence that decreases slowly with $n$. The fraction of points in each cluster converges at all but finitely many levels, hence the stabilities converge, and since the optimal selection is unique, the corresponding clusters are selected. Their sets of points at birth converge by \eqref{eq:bulk}.
\end{proof}

\section{Details of the Experiments}\label{app:details}

\paragraph{Software.} Python 3.12 with \pkg{hdbscan} 0.8.44, \pkg{scikit-learn} 1.10.0, \pkg{umap-learn} 0.6.1, \pkg{fast-plscan} 0.2.1 and \pkg{unshatter} 0.1.0. Selection is by excess of mass, and a single cluster is not allowed, as by default. The spanning tree is computed exactly (\code{approx\_min\_span\_tree=False}), except in Figure~\ref{fig:opening} and in the columns ``default'' and ``\pkg{BERTopic}'' of Table~\ref{tab:real}, which show the package exactly as it comes, and where Table~\ref{tab:tree} says so. The package sorts equal distances in an order that depends on the processor, so the number of clusters in a shattered sample can differ a little between computers. The second and third sample of Figure~\ref{fig:opening} gave $5{,}934$ and $11{,}964$ clusters on a Mac, and $5{,}924$ and $11{,}919$ on a Windows computer. The repaired result was the same. All scripts, raw results and random seeds are in the repository of \pkg{unshatter}.

\paragraph{Distributions.} ``Two blobs'' are two standard Gaussians in the plane with centres at distance $8$ and equal weights. ``Three blobs'' have their centres at the corners of an equilateral triangle with side $4$. ``Ring and blob'' puts half of the points on a circle of radius $5$, blurred by Gaussian noise with standard deviation $0.5$, and the other half into a Gaussian with the same standard deviation at its centre. ``Heavy tail'' is a multivariate Student $t$ distribution with three degrees of freedom, and ``uniform'' is uniform on the unit cube.

\paragraph{Constants (Table~\ref{tab:constants}).} Uniform points on a flat torus, so that there is no boundary; three samples per entry. We took the single linkage tree of the package and condensed it according to the definition in Section~\ref{sec:algorithm}, in which everything that breaks at the same radius breaks at once. The samples have $200{,}000$ points for $d=2$ and $d=3$, and $60{,}000$ for $d=5$. In two cells we went on to larger samples, because not all three had shattered. With $800{,}000$ points all three had for $d=3$, $k=15$ (with the tie rule of the package only two). With $250{,}000$ points only one of three had for $d=5$, $k=5$. The separate run in the caption has other random seeds. A cluster counts as giant if it holds more than a tenth of the points. The numbers for the square and the cube in Section~\ref{sec:fragments} also follow the definition; with the tie rule of the package they would be $6$, $23$, $6$ and $48$%
\unskip.

\paragraph{Large samples.} The package needs much memory when both $n$ and $k$ are large. For the cells of Figure~\ref{fig:map} with $nk>2\cdot10^7$ and for its right panel we used our own implementation of the exact tree, whose memory does not grow with $k$. It lets a cluster split into several parts at once. It gives the sizes of the clusters but no labels, so there a result counts as right if there are exactly three clusters and each holds between $15\%$ and $40\%$ of the points. We compared it with the package on $60$ small samples. In $4$ of them the selected clusters differed, each time because of ties (see the footnote in Section~\ref{sec:algorithm}); for the repaired selection there was no difference. The package itself was used for $1{,}040$ of the $1{,}290$ samples in the map.

\paragraph{Right panel of Figure~\ref{fig:map}.} For each $n$ we ran seven to nine values of $k$, with $100$ samples per value up to $n=40{,}000$, $40$ for $160{,}000$, $20$ for $640{,}000$ and $12$ beyond, and fitted a logistic curve in $\log k$ to the share of samples with exactly three clusters.

\paragraph{Default spanning tree (Table~\ref{tab:tree}).} A group of points is cut off correctly at distance $w$ if no point inside and point outside have a mutual reachability distance below $w$. So a tree need not be exact everywhere. For every supported split, and for the ten largest accidental ones because they decide about $\widehat m$, the software looks for the shortest connection that leaves the smaller side. If it is shorter than the one in the tree, it is added, and the longest edge of the resulting cycle is removed. This is repeated until no shorter connection is found. If too many points would have to be looked up (more than $n$ in five or more dimensions, twice as many for every dimension less), the software computes the exact tree instead. In Table~\ref{tab:layouts} a blob has a cluster of its own if the cluster takes at least $80\%$ of its points from the blob and contains at least a quarter of it; for three blobs this gives the same verdicts as the criterion of Table~\ref{tab:tree} and of the labelled samples in Figure~\ref{fig:map}, an adjusted Rand index of at least $0.8$ without the noise points. A repetition with other random seeds gave the same picture: $33$ and $39$ of $400$ samples with random places at least $4$ apart, and $1$ of $1{,}200$ with all distances at least $5$. With $40{,}000$ points, $k=80$ and $160$ and $40$ samples per layout these numbers were $5$ and $13$ of $80$, and $0$ of $240$.%
\unskip\ In all $5{,}280$ samples the corrected tree gave as many clusters as the exact one. The comparison on embeddings covers the eight collections in full and random subsamples of $10{,}000$ and $3{,}000$ points, each with $k=5$, $10$ and $15$; here the tree was computed again in $63$ of the $72$ runs. The errors of the default tree also cause false alarms, though only for thin clusters. On $4{,}912$ data sets with a single cluster, $3{,}400$ of them thin, the rule was mistaken $7$ times with the exact tree, $37$ times with the default tree, and $7$ times after the correction; all of these clusters were thin.%

\begin{table}[t]
\centering\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lrrrr@{}}
\toprule
 & \multicolumn{2}{c}{all found only with} & number & other\\
layout (distances in standard deviations) & exact tree & default tree & differs & labels\\
\midrule
equilateral triangle, side $4$ & 42 & 0 & 42 & 82\\
equilateral triangle, side $4.5$ & 6 & 0 & 6 & 106\\
equilateral triangle, side $5$ & 0 & 0 & 0 & 19\\
equilateral triangle, side $6$ & 0 & 0 & 0 & 0\\\addlinespace[2pt]
three in a row, $4$ apart & 29 & 0 & 30 & 138\\
three in a row, $5$ apart & 0 & 0 & 0 & 52\\
triangle with sides $4$, $6$, $7$ & 0 & 91 & 91 & 0\\
triangle with sides $5$, $7$, $8$ & 0 & 0 & 0 & 18\\\addlinespace[2pt]
$5$ at random places, at least $4$ apart & 13 & 22 & 40 & 53\\
$5$ at random places, at least $5$ apart & 0 & 0 & 0 & 0\\
$10$ at random places, at least $4$ apart & 19 & 18 & 45 & 44\\
$10$ at random places, at least $5$ apart & 0 & 1 & 1 & 0\\
\bottomrule
\end{tabular}
\caption{HDBSCAN with the exact and with the default spanning tree, for round Gaussian blobs in other layouts: $10{,}000$ points, $200$ samples per layout, half of them with $k=40$ and half with $k=80$. \emph{Found}: as many clusters as blobs, and every blob has one of its own. \emph{Number differs}: the two trees give different numbers of clusters. \emph{Other labels}: the same number, but the adjusted Rand index between the two results, with noise as a class of its own, is below $0.9$.}
\label{tab:layouts}
\end{table}

\paragraph{Single-peak data (Figure~\ref{fig:noise}).} For each of the three distributions, each $d\in\set{2,3,5,10}$ and each $k\in\set{5,10,15,30,60}$ there are $40$ samples with $1{,}000$ points, $40$ with $10{,}000$ and, for $d\le5$, $6$ with $100{,}000$. Densities are ratios of distances to the power $d$, with the true $d$.

\paragraph{Local dimension and thin clusters.} Let $r_j$ be the distance from a point to its $j$-th nearest neighbour. Where the density on $\R^d$ is constant, $\E\log r_b-\E\log r_a=(\psi(b)-\psi(a))/d$ with the digamma function $\psi$. So we estimate the dimension between the $a$-th and the $b$-th neighbour by $\psi(b)-\psi(a)$, divided by the mean of $\log(r_b/r_a)$ over $2{,}000$ random points; compare \citet{levina2004}. This is done twice: between the $ke^{-\tau}$-th and the $k$-th neighbour, which gives $d_1$, and between the $k$-th and the $ke^{\sigma}$-th, which gives $d_2$. A typical point has these numbers of neighbours within the radius of the densest spot that noise can make, of a typical spot, and of the sparsest spot. The second estimate is made within clusters: a first pass undoes all splits that stay below $\tau$, and a point whose $ke^\sigma$-th neighbour then belongs to another cluster enters the mean with the value for $d_1$. Estimates above $95\%$ of the number of coordinates are set to this number. A split is undone if
\[
  d_1\log\frac{\lambda_{\mathrm{peak}}}{\lambda_{\mathrm{split}}}<\tau+\omega\,\frac{d_1}{d_2}\,\sigma,\qquad \omega=\frac{D-d_2}{D-1},
\]
where $D$ is $d_1$ restricted to $[2,3]$, and $\omega$ is restricted to $[0,1]$. Here $\omega=0$ if the clusters are as thick at the scale of a gap as they are close by, or have three or more dimensions there, and $\omega=1$ if they look like a line; the factor $d_1/d_2$ is needed because near the gap the number of neighbours grows with the power $d_2$ of the distance. The two ends follow from the tail bounds, the interpolation is a heuristic. (For large $k$ on a line, the cheapest way to make a peak and a gap with $k$ points reaches $2.22\sqrt{\log n/k}$ for the logarithm of the ratio. This is more than $\tau\approx1.41\sqrt{\log n/k}$ and less than $\tau+\sigma\approx2.83\sqrt{\log n/k}$.) We tested it on $5{,}100$ samples with a single cluster and $1{,}000$, $4{,}000$ or $16{,}000$ points, for $k\in\set{5,10,15,30}$: on a line (normal, uniform and exponential), on a circle, along bands and tubes of ten widths around a circle, uniform on a square and in a cube, and normal in the plane. The threshold \eqref{eq:poisson} alone was exceeded in $924$ of them, and the software's threshold in $16$, by at most $10\%$.%
\unskip\ The rule uses the average thickness, and this is not enough where thick and thin parts mix. We also drew $600$ samples in which half of the points form a Gaussian and the other half a thin tail attached to it, or a thin line inside it. There the software's threshold was exceeded in $57$, $9$, $7$ and $0$ of $150$ samples for $k=5$, $10$, $15$ and $30$.%

\paragraph{Stars.} From the third data release of the \emph{Gaia} mission \citep{gaiadr3} we took all stars with a parallax above $5$ milliarcseconds (nearer than $200$ parsec) that is known to better than $5\%$, with a renormalised unit weight error below $1.4$, brighter than magnitude $14$: $377{,}899$ stars. The five coordinates are the position in parsec and the two components of the velocity across the line of sight, where $1$ km/s counts as $6$ parsec. This factor is the one that \citet{kerr2021} chose for clustering stars over the whole sky. The reference clusters are those of \citet{babusiaux2018} that are nearer than $200$ parsec. The \emph{core} of a star cluster consists of the stars that are within $5$ parsec of its centre and move within $3$ km/s of its mean velocity. We say that a star cluster is \emph{found} if some reported cluster contains at least half of its core, and at least half of the stars of this reported cluster are within $30$ parsec of the centre. In the case of Figure~\ref{fig:stars} this strict rule counts seven. The eighth is Alpha Persei: its cluster contains the complete core, but it is so extended that only $49.5\%$ of its stars are within $30$ parsec.

Table~\ref{tab:stars} contains all $20$ runs. The package breaks ties between equal distances by the order of the rows, and not in the same way on every computer. In five random orders of the $377{,}899$ stars the stock algorithm reported between $2$ and $32$ clusters for $k=5$ and found no star cluster, while the repaired version reported $44$ clusters and found the same seven each time; for $k=10$ it reported $29$ or $31$ and found all eight each time. (The order of the rows also decides at which $2{,}000$ points the dimension is estimated.) With other factors between the units ($2$, $4$ and $10$ parsec for $1$ km/s), $136{,}989$ stars and $k=10$ or $15$, the stock algorithm finds no star cluster in five of six runs, and the repaired version finds seven or eight in all of them.

\begin{table}[t]
\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}r@{\hspace{10pt}}rrr@{\hspace{12pt}}rrr@{\hspace{12pt}}rrr@{\hspace{12pt}}rrr@{\hspace{12pt}}rrr@{}}
\toprule
 & \multicolumn{3}{c}{$79{,}217$} & \multicolumn{3}{c}{$136{,}989$} & \multicolumn{3}{c}{$201{,}404$} & \multicolumn{3}{c}{$279{,}685$} & \multicolumn{3}{c}{$377{,}899$}\\
$k$ & found & \# & \% & found & \# & \% & found & \# & \% & found & \# & \% & found & \# & \%\\
\midrule
\multicolumn{16}{@{}l}{\emph{HDBSCAN}}\\[1pt]
5 & 0 & 2 & 99 & 0 & 3 & 100 & 0 & 5 & 100 & 0 & 8 & 100 & 0 & 2 & 100\\
10 & 0 & 2 & 88 & 0 & 5 & 76 & 0 & 2 & 86 & 0 & 2 & 92 & 0 & 2 & 91\\
15 & 7 & 30 & 1 & 0 & 2 & 41 & 8 & 63 & 1 & 0 & 2 & 64 & 0 & 2 & 86\\
20 & 1 & 2 & 25 & 0 & 2 & 38 & 8 & 40 & 1 & 8 & 45 & 0 & 0 & 2 & 32\\
\midrule
\multicolumn{16}{@{}l}{\emph{with accidental splits undone}}\\[1pt]
5 & 7 & 20 & 1 & 8 & 23 & 0 & 7 & 28 & 0 & 7 & 32 & 0 & 7 & 44 & 0\\
10 & 7 & 13 & 1 & 7 & 15 & 1 & 6 & 17 & 1 & 7 & 22 & 0 & 8 & 29 & 0\\
15 & 1 & 2 & 24 & 8 & 12 & 1 & 7 & 16 & 1 & 6 & 18 & 0 & 8 & 25 & 0\\
20 & 1 & 2 & 25 & 1 & 2 & 20 & 6 & 9 & 1 & 6 & 16 & 0 & 8 & 18 & 1\\
\bottomrule
\end{tabular}
\caption{Stars within $200$ parsec. The columns add fainter stars from left to right (number of stars above). \emph{found}: how many of the eight known star clusters are found, by the strict rule in the text; \emph{\#}: number of reported clusters; \emph{\%}: share of all stars in the largest one.}
\label{tab:stars}
\end{table}

\paragraph{Embeddings.} The image features come from DINOv2 ViT-L/14 \citep{oquab2024} and CLIP ViT-L/14 \citep{radford2021}, the text features from the OpenAI model \code{text-embedding-3-small}. The collections are CIFAR-10 and CIFAR-100 \citep{krizhevsky2009}; Reddit posts by subreddit and arXiv titles by field, both from the clustering tasks of \citet{muennighoff2023}; DBpedia descriptions at the third level of its classes; and the intent data sets MASSIVE \citep{fitzgerald2023} and CLINC150 \citep{larson2019}. We reduced each collection once with UMAP \citep{mcinnes2018umap} to five dimensions, with $15$ neighbours, minimal distance $0$ and the cosine distance, and then drew subsamples without replacement. For the full collections and $k=10$ the local dimension $d_1$ lies between $2.0$ and $3.6$, and $d_2$ between $1.5$ and $3.2$.

\paragraph{Data without structure.} We drew $3{,}000$, $10{,}000$ and $30{,}000$ points from three Gaussian distributions: the standard one in $20$ dimensions, and two with the mean and the average within-class covariance of the CIFAR-10 and Reddit features. UMAP reduced them to $5$ and to $2$ dimensions. With four random seeds this gives $72$ data sets.

\paragraph{PLSCAN.} We ran \pkg{fast-plscan} with \code{min\_samples} equal to $4$, $5$ and $15$. Table~\ref{tab:real} shows the value $5$, which was the best on average.

\bibliography{refs}
\end{document}